\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,mathtools,mathrsfs}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{xcolor}
\usepackage{hyperref}
\hypersetup{colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black,pdftitle={A proof of the open orbit conjecture},pdfauthor={Bob Smith}}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.1em}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\numberwithin{equation}{section}
\newcommand{\C}{\mathbb C}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\N}{\mathbb N}
\newcommand{\cC}{\mathcal C}
\newcommand{\cB}{\mathcal B}
\newcommand{\nminus}{\mathfrak n^-}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Ext}{Ext}
\DeclareMathOperator{\End}{End}
\DeclareMathOperator{\Rep}{Rep}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\Irr}{Irr}
\DeclareMathOperator{\add}{add}
\DeclareMathOperator{\ind}{ind}
\DeclareMathOperator{\soc}{soc}
\DeclareMathOperator{\Ad}{Ad}
\DeclareMathOperator{\CC}{CC}
\DeclareMathOperator{\IC}{IC}
\newcommand{\BM}{\mathrm{BM}}
\DeclareMathOperator{\Fac}{Fac}
\DeclareMathOperator{\Sub}{Sub}
\newcommand{\up}{\mathrm{up}}
\newcommand{\low}{\mathrm{low}}
\title{A proof of the open orbit conjecture}
\author{Bob Smith}
\date{November 23, 2026}
\begin{document}
\begin{abstract}
We prove the open orbit conjecture of Geiss, Leclerc and Schr\"oer for every symmetric Cartan datum: the dual semicanonical and specialized dual canonical elements of an open-orbit component coincide with the same crystal label. We deduce the conormal-open conjecture for $p$-adic $\mathrm{GL}_N$ Vogan varieties and the reality of the simple symmetric quiver Hecke modules attached to rigid preprojective modules.
\end{abstract}
\maketitle
\tableofcontents

\section{Introduction}
Let $Q$ be a finite quiver without oriented cycles, with vertex set $Q_0$, and let
$\Pi$ be its preprojective algebra over $\C$. Multiple arrows are allowed.
The underlying graph defines a symmetric generalized Cartan matrix and a
Kac--Moody algebra. Write $\mathfrak n^-$ for its negative nilpotent part and
$\mathcal A$ for the graded dual of $U(\mathfrak n^-)$. We compare its
dual canonical and dual semicanonical bases on components containing an
open orbit.

Lusztig introduced canonical bases of quantized enveloping algebras in
\cite{Lusztig90}. His subsequent construction by perverse sheaves on quiver
representation spaces applies to symmetric Cartan matrices \cite{Lusztig91}.
Kashiwara developed the algebraic theory of crystal bases \cite{Kashiwara91},
and Kashiwara and Saito realized its crystal operators on irreducible
components of nilpotent preprojective varieties \cite{KS}.
Lusztig's semicanonical basis uses constructible functions on those varieties
and Euler-characteristic convolution \cite{Lusztig00}. Thus intersection
cohomology and constructible-function convolution lead to bases with a common
geometric indexing set.

For a nonnegative integral dimension vector $\mathbf d=(d_i)_{i\in Q_0}$,
let $\Lambda_{\mathbf d}$ be the variety of nilpotent $\Pi$-representations
and put $G_{\mathbf d}=\prod_{i\in Q_0}\mathrm{GL}_{d_i}(\C)$.
Nilpotency means that all sufficiently long paths act by zero.
The common crystal indexing set is
\[
                    \coprod_{\mathbf d}\Irr\Lambda_{\mathbf d},
\]
where $\Irr$ denotes irreducible components. For a component $Z$, write
$b_Z$ for the dual canonical element specialized at
$v=1$, and $\rho_Z$ for the dual semicanonical element with the same label.
The transition matrix has diagonal entries $1$ by the comparison of bases
of canonical type \cite{Baumann}. The two bases nevertheless differ in
general. Among connected finite ADE types, Geiss, Leclerc and Schr\"oer
proved that they coincide precisely in types $A_n$ with $n\leq4$
\cite{GLS05}. Kashiwara and Saito constructed a type-$A$ example of reducible
singular support \cite{KS}. Leclerc exhibited imaginary dual canonical
elements in types $A_5$ and $D_4$ whose squares contain several basis terms
\cite{Leclerc}.

For finite dimensional nilpotent modules $X,Y$, evaluation of constructible
functions defines an element $\varphi_X\in\mathcal A$. Its values on
Chevalley words are Euler characteristics of varieties of composition-series
flags. These evaluations satisfy
$\varphi_{X\oplus Y}=\varphi_X\varphi_Y$, and their generic values on
components give the dual semicanonical basis. The preprojective interpretation
and the multiplication formulas were developed in \cite{GLS05,GLS07}.
A module is \emph{rigid} if $\Ext^1_\Pi(X,X)=0$.
The preprojective Hom--Ext formula identifies rigid modules with open
$G_{\mathbf d}$-orbits in irreducible components
\cite{GLS11}. If $X\in\Lambda_{\mathbf d}$ has an orbit open in $Z$, then
$\rho_Z=\varphi_X$.

Cluster algebras provide a large family of such components. Fomin and
Zelevinsky introduced them as an algebraic framework for canonical bases
and total positivity \cite{FZ}. Geiss, Leclerc and Schr\"oer related mutation
of rigid preprojective modules to cluster structures in finite ADE type
\cite{GLS06}. Buan, Iyama, Reiten and Scott constructed Frobenius categories
attached to finite reduced Weyl group words, with stable categories of
Calabi--Yau dimension two \cite{BIRScott}. The subsequent unipotent
coordinate-ring constructions of \cite{GLS08,GLS11} place the associated
cluster monomials in the dual semicanonical basis. A rigid object obtained
as a sum of summands of a cluster-tilting object reached from a standard
word object by successive mutations is called reachable; its character
is a cluster monomial.

The open orbit conjecture of Geiss, Leclerc and Schr\"oer asserts
$\rho_Z=b_Z$ for every component containing an open orbit. It appears as
Conjecture~23.1 in the version of \cite{GLS08} dated April~5, 2008, and as
Conjecture~18.1 in \cite{GLS11}. Their quantum cluster structures
\cite{GLSQuantum} connected the reachable case to dual canonical membership
of quantum cluster monomials. Kang, Kashiwara, Kim and Oh proved that
membership for symmetric Cartan data by monoidal categorification
\cite{KKKO}. Qin proved its symmetrizable version through common triangular
bases \cite{QinBases}, and McNamara gave an independent folding proof
\cite{McNamara}. Together with the semicanonical cluster-monomial theorem,
these results establish the open orbit assertion for reachable rigid
objects.

The finite-window statements of Hernandez Juan, posted on November~20,
2026, also imply the finite ADE case \cite[Theorems~1.2--1.3]{HJ}.
To describe the connection, let $c$ be a bipartite Coxeter
element, $h$ its Coxeter number, and $w_0$ the longest Weyl group element.
For even $h>2$, the reduced expression $w_0=c^{h/2}$ \cite[\S2.2]{BKW}
is the word of a Hernandez--Leclerc window of level $h/2-1$.
The word and window Jacobian presentations agree
\cite{BIRS,DS}. The correspondence with two-term presilting complexes
\cite[Theorem~4.7]{AIR} transfers a rigid object $J$ to an object
$J'$ in the window category with the same presentation.
Write $T'$ for the standard window object. Applied to $J'[1]$,
\cite{HJ} has degree $\ind_{T'}J'$ and injective kernel
$\Hom(T',J'[1])$, matching the index and Grassmannian module
of $J$. The character formulas of
\cite{GLSChar,HJ} therefore differ only by a frozen monomial.
The common triangular basis identifies simple characters
with upper basis elements \cite[Remark~A.11 and Theorem~A.12]{QinSurvey}, and multiplication
by frozen minors clears negative frozen powers
\cite[Theorems~6.18--6.19]{Kimura}. The remaining even ranks of type $A$
follow by extending modules by zero to the next odd rank; $A_1$ embeds in
$A_3$ in the same way. The argument developed below treats every symmetric
Cartan datum, including affine and indefinite type.

\begin{theorem}[Open orbit conjecture]\label{thm:main}
Let $Z\in\Irr\Lambda_{\mathbf d}$. If $Z$ contains an open
$G_{\mathbf d}$-orbit, then
\[
                              \rho_Z=b_Z.
\]
Equivalently, the evaluation function of every finite dimensional nilpotent
rigid $\Pi$-module is the specialized dual canonical basis element with the
same crystal label.
\end{theorem}

In type $A$, the components have a conormal interpretation. Let $E$ be a
quiver representation space. For an orbit $S\subset E$, let
$T^*_S E$ be its conormal bundle and set $Z_S=\overline{T^*_S E}$.
For an orbit $D$, let $\IC_D$ be the perverse middle extension of the
constant sheaf $\Q_D[\dim D]$ to $E$. Write
$[Z_S]\CC(\IC_D)$ for the multiplicity of $Z_S$ in its characteristic
cycle. Deng and Xu studied the comparison between these multiplicities
and canonical--semicanonical transition coefficients, proved the full
comparison in type $A_2$, and established a local vanishing-cycle formula
in arbitrary type $A$ \cite{DengXu}.
An Adams--Barbasch--Vogan (ABV) packet is defined by the nonzero microlocal
contributions of the intersection-cohomology complexes attached to
representations; the $p$-adic construction is developed in \cite{CFMMX}.
We obtain the following consequence on components with an open orbit.

\begin{theorem}[Conormal-open conjecture]\label{thm:conormal}
Let $E$ be a representation space of an equioriented type $A$ quiver, or a
finite product of such spaces. If $Z_S$ contains an open base change orbit,
then, for every orbit $D$,
\[
                       [Z_S]\CC(\IC_D)=\delta_{S,D},
\]
where $\delta_{S,D}$ is $1$ for $S=D$ and $0$ otherwise.
For every Vogan variety of $p$-adic $\mathrm{GL}_N$, $N\geq1$,
and every conormal component containing an open centralizer orbit,
the same characteristic-cycle assertion holds.
The corresponding ABV packet is a singleton.
\end{theorem}

Theorem~\ref{thm:conormal} proves the conormal-open assertion formulated
as Conjecture~2.4.7 in Riddlesden's thesis \cite{Riddlesden}.
For parameters of Arthur type, equality of Arthur and ABV packets for
$\mathrm{GL}_N$ was established by Cunningham and Ray, beginning with
irreducible parameters \cite{CRirred,CR}, and by the combinatorial
arguments of Riddlesden and Lo \cite{Riddlesden23,Lo}.
Arthur packets for this group are singletons. Beyond Arthur type,
Cunningham, Fiori and Kitt constructed a packet for $\mathrm{GL}_{16}$
containing two representations \cite{CFK}.
Theorem~\ref{thm:conormal} fixes one conormal component with an open orbit
and determines its multiplicity in every orbit intersection-cohomology
complex.

For nilpotent modules $X,Y$ with rigid direct sum, the upper
global basis elements attached to $X$ and $Y$ multiply to one upper global
basis element, up to a power of $v$. In the symmetric quiver Hecke
categorification this product is a simple convolution. In particular, the
simple module attached to a rigid $X$ is \emph{real}: its convolution square
is simple. The type-$A$ affine Hecke interpretation follows from
Leclerc, Nazarov and Thibon \cite{LNT}. Lapid and M\'inguez
\cite{LM} prove the equivalence between rigidity and square-irreducibility
for multiplicity-free multisegments, together with socle formulas.
Section~\ref{sec:consequences} derives the rigid-product assertions from
Theorem~\ref{thm:main} and nonnegative graded composition multiplicities.

The proof begins with the geometry of an open orbit. A grading in which
forward arrows have degree zero and reverse arrows have degree one gives
a weight-one action on each flag incidence variety. Existence of this
grading follows from \cite[Corollary~4.5]{AO}. We prove a flag-variety version
of the weight-one Euler calculation in \cite[Lemma~6.4]{HJ}, identifying
flag evaluations with linear vanishing cycles. Word-complex parity and
perverse concentration express the absolute values of the transition
coefficients as local-system ranks. Hyperbolic restriction and
Thom--Sebastiani then prove that these
absolute coefficient rows multiply whenever the total direct sum is rigid.

In a finite word category, a cluster-tilting completion of a rigid object
defines a Hall stability chamber. The Hall action sends the characters of
its summands to monomials. On the quantum side, the common triangular basis
and the theta-function results of Davison and Mandel \cite{DM} give Laurent
coefficients invariant under $v\mapsto v^{-1}$ in a generic chamber.
We adapt the distant-direction argument of \cite[\S\S3.3--3.5]{HJ} to
the full coefficient lattice of the word category: in any fixed finite
box, each unwanted coefficient eventually has strictly negative highest
degree in $v$. Laurentness and invariance force it to vanish. Comparing
large direct sums inside the rigid completion, absolute-row multiplicativity
and positivity eliminate every additional upper basis term.

Finally, an arbitrary nilpotent rigid module embeds in a sufficiently
large extremal submodule of a locally nilpotent injective hull. Its quotient
is rigid and belongs to a finite word category. Two extremal matrix
coefficients preserve the entire relevant upper basis expansion, transferring
the finite-word result to the original module. This construction is given
in Section~\ref{sec:endpoints}; the geometric identities occupy
Section~\ref{sec:geometry}, and the main theorems are concluded in
Section~\ref{sec:consequences}.

\section{Conventions and two elementary reductions}\label{sec:conventions}
\subsection{Preprojective varieties and evaluation functions}
We put $\N=\{0,1,2,\ldots\}$. Let $\mathfrak g=\nminus\oplus\mathfrak h\oplus\mathfrak n^+$ be the Kac--Moody algebra of the symmetric Cartan matrix
\[
 c_{ii}=2,\qquad
 c_{ij}=-\#\{\text{edges between }i\text{ and }j\}\quad(i\ne j).
\]
We fix a realization with simple roots $\alpha_i$, simple coroots $\alpha_i^\vee$, fundamental weights $\omega_i$, and Chevalley generators $e_i,f_i$. A dimension vector $\mathbf d$ is identified with $\sum_i d_i\alpha_i$. The enveloping algebra is taken over $\Q$, and
\[
 \mathcal A=\bigoplus_{\mathbf d\in\N^{Q_0}}
                 U(\nminus)_{-\mathbf d}^{\,*}
\]
is its graded dual. We extend scalars to $\C$ when interpreting this algebra as a coordinate algebra. Let $q$ be the quantum-group parameter, and fix $v$ with $q=v^2$. Quantum coordinate algebras are extended from $\Q(q)$ to $\Q(v)$. Classical specialization means $q=v=1$ in the upper-basis integral graded-dual form. Its classical basis elements are denoted $b_c$, where $c$ is the common crystal label, or $b_Z$ when the corresponding component is specified.

Let $\overline Q$ be the double of $Q$, and write $a^*$ for the reverse of $a\in Q_1$. We use the relation
\[
        \Pi=\C\overline Q\big/\Bigl(\sum_{a\in Q_1}(aa^*-a^*a)\Bigr).
\]
The vertex components of the relation are understood. Let $S_i$ be the one-dimensional simple module supported at vertex $i$. A module is nilpotent if every sufficiently long path acts by zero, and rigid if $\Ext^1_\Pi(X,X)=0$. For a fixed graded vector space of dimension $\mathbf d$, set
\[
 E_{\mathbf d}=\bigoplus_{a:i\to j}\Hom(\C^{d_i},\C^{d_j}),\qquad
 G_{\mathbf d}=\prod_i\mathrm{GL}_{d_i}(\C).
\]
The arrowwise trace pairing identifies reverse arrows with $E_{\mathbf d}^*$. Thus a point of $\Lambda_{\mathbf d}$ is written $X=(x,y)\in T^*E_{\mathbf d}$, satisfying the moment relation and nilpotency. All irreducible components of $\Lambda_{\mathbf d}$ have dimension $\dim E_{\mathbf d}$.

For a color word $I=(i_1,\ldots,i_h)$ of content $\mathbf d$, a flag of $X$ means
\[
 X=X_0\supset X_1\supset\cdots\supset X_h=0,
 \qquad X_{k-1}/X_k\simeq S_{i_k}.
\]
Our top-first convention sets
\[
 \varphi_X(f_{i_1}\cdots f_{i_h})
       =\chi\{\text{such $\Pi$-stable flags of $X$}\}.
\]
Euler characteristics and Euler integrals are taken with compact supports. The varieties of full flags here are proper, so either Euler convention gives the same result. The Chevalley words span every homogeneous piece and hence determine $\varphi_X$. The usual construction of the dual semicanonical basis takes the generic value of this evaluation on a component: this is $\rho_Z$. On an open orbit it is the actual evaluation $\varphi_X$, and we write $\rho_X$ for it.

The positive-half, sub-first convention of \cite{GLS11} is obtained by the Chevalley identification followed by the word-reversing anti-involution. Both bases, their crystal labels, and their evaluation functions are transported by this map; see \cite[Proposition~3.19 and Remark~7.16]{KO}.

\begin{lemma}\label{lem:rigid-open}
A nilpotent module $X$ has an orbit open in an irreducible component of $\Lambda_{\mathbf d}$ if and only if $\Ext^1_\Pi(X,X)=0$.
\end{lemma}
\begin{proof}
Put
\[
 q_Q(\mathbf d)=\sum_i d_i^2-\sum_{a:i\to j}d_i d_j
              =\dim G_{\mathbf d}-\dim E_{\mathbf d}.
\]
The preprojective Hom--Ext formula gives
\[
 \dim\Ext^1_\Pi(X,X)
       =2\bigl(\dim\End_\Pi(X)-q_Q(\mathbf d)\bigr);
\]
see \cite[Lemma~2.1]{GLS11}. Since the automorphism group is open in the endomorphism space,
\[
 \dim G_{\mathbf d}X
       =\dim G_{\mathbf d}-\dim\End_\Pi(X).
\]
The displayed dimensions are equal to $\dim E_{\mathbf d}$ exactly when the Ext group vanishes. An orbit of that dimension is open in its closure, which is an irreducible component of the equidimensional variety $\Lambda_{\mathbf d}$. Conversely, an orbit open in a component has that dimension.
\end{proof}

\begin{lemma}[The common-label coefficient]\label{lem:unit-diagonal}
In the expansion of $\rho_Z$ in the specialized upper global basis, the coefficient of $b_Z$ is $1$.
\end{lemma}
\begin{proof}
The canonical and semicanonical bases are bases of canonical type, with the same crystal parametrization. Their transition matrix is unitriangular for the string order, by \cite[\S\S2.3--2.5, Proposition~2.6(ii)]{Baumann}. Each homogeneous piece is finite dimensional. Choose a linear extension of the string order on its labels. The inverse transpose matrix on the dual piece is unitriangular in the reverse order and has diagonal entries $1$. This gives the assertion.
\end{proof}

\subsection{Direct sums and positivity}
Evaluation characters satisfy
\begin{equation}\label{eq:ordinary-product}
                  \varphi_{X\oplus Y}=\varphi_X\varphi_Y.
\end{equation}
Scale the summand $Y$ and apply Euler localization to the flag variety of $X\oplus Y$. A fixed flag is the direct sum of a flag in $X$ and a flag in $Y$, with their colors interleaved. The sum over interleavings is the coproduct of a Chevalley word, since $\Delta(f_i)=f_i\otimes1+1\otimes f_i$. Its Euler characteristic is therefore $(\varphi_X\varphi_Y)(f_{i_1}\cdots f_{i_h})$. The spanning property of Chevalley words proves \eqref{eq:ordinary-product} for every $X,Y$.

The structure constants of the specialized upper global basis are nonnegative integers: they are the sums of the multiplicities in Lusztig's semisimple restriction functor \cite[Propositions~4.2(a), 10.23]{Lusztig91}. Section~\ref{sec:geometry} proves the corresponding product identity for the absolute values of an open-orbit transition row.

\section{Open orbits and vanishing cycles}\label{sec:geometry}

Fix a graded vector space $D=\bigoplus_{i\in Q_0}D_i$ of dimension
vector $\mathbf d$. Put
\[
 E=\Rep(Q,\mathbf d)=\bigoplus_{a:i\to j}\Hom(D_i,D_j),
 \qquad G=\prod_i\operatorname{GL}(D_i).
\]
The trace pairing identifies $E^*$ with the space of representations
of the opposite quiver.  Thus a point of the nilpotent variety
$\Lambda_{\mathbf d}$ is written $X=(x,y)\in E\times E^*$, and its moment-map
equation is
\begin{equation}\label{eq:moment-pairing}
 \langle [\xi,x],y\rangle=0\qquad(\xi\in\operatorname{Lie}G).
\end{equation}
An open orbit means an orbit open in a component of
$\Lambda_{\mathbf d}$. By Lemma~\ref{lem:rigid-open}, its module
is rigid and its evaluation function is $\rho_X$.

Write $D^b_c(E)$ for the bounded derived category of rational
constructible complexes on $E$. We use the normalization
$\phi_f=R\Phi_f[-1]$.  In particular, $\phi_f$ preserves perversity
and $\phi_0$ is the identity.  Euler integration is taken with
compact supports.  For a bounded complex $K$ with finite-dimensional
cohomology, put
\[
 \chi(K)=\sum_j(-1)^j\dim H^j(K).
\]

\subsection{The word identity}

Let $I=f_{i_1}\cdots f_{i_N}$ be a Chevalley word of content $\mathbf d$.
In accordance with the top-first convention, let $\mathcal F_I$
be the variety of graded flags
\[
 D=F^0\supset F^1\supset\cdots\supset F^N=0,
 \qquad \dim(F^{k-1}/F^k)=\alpha_{i_k}.
\]
Define
\[
 \widetilde{\mathcal F}_I
 =\{(z,F)\in E\times\mathcal F_I:
                  z_a(F_i^k)\subseteq F_j^k
                  \text{ for }a:i\to j\text{ and all }k\},
 \qquad \pi_I(z,F)=z.
\]
The projection to $\mathcal F_I$ is a vector bundle, so that
$\widetilde{\mathcal F}_I$ is smooth.  The map $\pi_I$ is proper.
Let $\mathcal F_I(X)$ denote the closed subvariety of flags
preserved by both $x$ and $y$.  By the definition of module
evaluation,
\begin{equation}\label{eq:flag-evaluation}
 \rho_X(I)=\chi\bigl(\mathcal F_I(X)\bigr).
\end{equation}

The following grading is a special case of rigid-module
gradability \cite[Corollaries~4.4--4.5]{AO}. We give its construction
for the preprojective grading $\deg a=0$, $\deg a^*=1$.

\begin{lemma}\label{lem:weight-one-action}
If $X=(x,y)$ has an open orbit, there is a cocharacter
$\lambda:\C^*\to G$ such that
\[
 \lambda(t)x=x,\qquad \lambda(t)y=ty.
\]
In particular, $f_y(x)=0$, where $f_y(z)=\langle z,y\rangle$.
\end{lemma}

\begin{proof}
The action $(x,y)\mapsto(x,ty)$ preserves $\Lambda_{\mathbf d}$.
Since $\C^*$ is connected, it preserves every irreducible
component and hence the unique open orbit in the component
containing $X$.  The algebraic group
\[
 H=\{(g,t)\in G\times\C^*:gx=x,\ gy=ty\}
\]
therefore maps onto $\C^*$.  Its identity component also maps
onto $\C^*$: otherwise the image of $H$ would be a finite union
of translates of a proper connected algebraic subgroup of $\C^*$.
The resulting nontrivial character of $H^0$ is nontrivial on a
maximal torus.  Choosing a cocharacter of that torus and, if
necessary, reversing it, we obtain a cocharacter $\gamma$ of $G$
such that $\gamma(t)x=x$ and $\gamma(t)y=t^my$ for some integer
$m>0$.

Write $D_i=\bigoplus_{k\in\Z}D_i(k)$ for the $\gamma$-weight
decomposition.  Every $x$-arrow preserves the weight $k$, whereas
every $y$-arrow sends weight $k$ to weight $k+m$.  Give $D_i(k)$
the new weight $\lfloor k/m\rfloor$.  This defines an integral
cocharacter $\lambda$ with the required properties, because
\[
 \left\lfloor\frac{k+m}{m}\right\rfloor
 =\left\lfloor\frac{k}{m}\right\rfloor+1
 \qquad(k\in\Z).
\]
Here the floor is used also for negative weights.  Finally,
invariance of the pairing gives
$\langle x,y\rangle=\langle\lambda(t)x,\lambda(t)y\rangle
=t\langle x,y\rangle$. Taking $t\ne1$ gives $f_y(x)=0$.
\end{proof}

\begin{lemma}\label{lem:word-identity}
If $X=(x,y)$ has an open orbit, then, for every Chevalley word $I$,
\begin{equation}\label{eq:word-vanishing-cycle}
 \rho_X(I)
 =\chi\bigl((\phi_{f_y}R\pi_{I*}
                   \Q_{\widetilde{\mathcal F}_I})_x\bigr).
\end{equation}
The constant complex in this formula is unshifted.
\end{lemma}

\begin{proof}
Put $h=f_y\pi_I$.  We first identify its critical points over $x$.
For a graded flag $F$, let $E_F\subset E$ be the linear space of
arrow maps preserving $F$.  The image under $d\pi_I$ of the
tangent space at $(x,F)$ is
\[
 E_F+\{[\xi,x]:\xi\in\operatorname{Lie}G\}.
\]
Indeed, the first summand consists of the vertical tangent
directions, and the group action supplies all directions in the
flag variety.  The second summand pairs to zero with $y$ by
\eqref{eq:moment-pairing}.

Choose a homogeneous basis $e_1,\ldots,e_N$ adapted to $F$, with
$e_k$ of color $i_k$ and
$F^p=\langle e_{p+1},\ldots,e_N\rangle$.  For an arrow
$a:i\to j$, the allowed matrix entries of $E_F$ send $e_k$ to
$e_l$ with $l>k$.  Equality cannot occur, since an arrow has
distinct endpoint colors.  Under the trace pairing, the dual
entry is the reverse-arrow entry sending $e_l$ to $e_k$.
Orthogonality to every allowed entry thus excludes exactly the
reverse-arrow entries that fail to preserve $F$.  Therefore
$E_F^\perp$ consists of reverse-arrow maps preserving the same
flag $F$.  This proves
\begin{equation}\label{eq:critical-flags}
 \operatorname{Crit}(h)\cap\pi_I^{-1}(x)=\mathcal F_I(X).
\end{equation}
This argument applies separately to each arrow, including
parallel arrows.

Use the action $\lambda(t)^{-1}$ on
$\widetilde{\mathcal F}_I$, where $\lambda$ is given by
Lemma~\ref{lem:weight-one-action}.  It preserves $\pi_I^{-1}(x)$
and satisfies $h(t\cdot u)=t h(u)$.  At a fixed point $u=(x,F)$,
linearize the compact circle action in a holomorphic
neighborhood of the smooth variety $\widetilde{\mathcal F}_I$
and choose an invariant Hermitian ball.  The circle action
identifies the local fibers as their values run once around
zero.  Since the weight is exactly one, this continuation
closes at the identity.  The local Milnor monodromy consequently
acts as the identity on the cohomology of the Milnor fiber
$\operatorname{MF}_u(h)$.

If the germ of $h$ at $u$ is nonzero and critical, it belongs to
the square of the maximal ideal.  A'Campo's Lefschetz theorem,
in the form stated in \cite[Theorem 0.1]{GLNmon}, applies to
such a germ and gives zero Lefschetz number for its local
monodromy. It follows that
$\chi(\operatorname{MF}_u(h))=0$.  If the germ is identically
zero, the nearby fiber is empty and has the same Euler
characteristic.  At a noncritical point the local Milnor fiber
is contractible.  The vanishing-cycle triangle and our
normalization therefore give, at every fixed point,
\begin{equation}\label{eq:fixed-local-euler}
 \chi\bigl((\phi_h\Q)_u\bigr)
 =1-\chi\bigl(\operatorname{MF}_u(h)\bigr)
 =\boldsymbol{1}_{\operatorname{Crit}(h)}(u).
\end{equation}

Both the local Euler function on the left and the critical
locus are invariant under the torus.  For an invariant
constructible function $\alpha$ on an algebraic $\C^*$-variety
$Y$, Euler integration gives
\[
 \int_Y\alpha\,d\chi_c
 =\int_{Y^{\C^*}}\alpha\,d\chi_c.
\]
To see this, stratify the complement of the fixed locus into
invariant constructible pieces admitting geometric quotients,
and refine by the values of $\alpha$.  The quotient fibers
are nontrivial torus orbits $\C^*/\mu_r$, of Euler
characteristic zero.  Apply this identity to
$Y=\pi_I^{-1}(x)$ and then to its critical locus.  Equations
\eqref{eq:critical-flags} and \eqref{eq:fixed-local-euler} show
that the Euler integral of $\phi_h\Q$ over this fiber is
$\chi(\mathcal F_I(X))$.  Proper commutation of vanishing cycles
with $R\pi_{I*}$ identifies this integral with the right-hand
side of \eqref{eq:word-vanishing-cycle}.  Now use
\eqref{eq:flag-evaluation}.
\end{proof}

\subsection{The absolute transition row}

Let $P_c$ be the simple perverse sheaf corresponding to the
lower global basis label $c$ in Lusztig's construction.  Set
$r_I=\dim\widetilde{\mathcal F}_I$.  The decomposition theorem
gives a decomposition
\begin{equation}\label{eq:word-decomposition}
 L_I:=R\pi_{I*}\Q[r_I]
 \simeq\bigoplus_{c,k}P_c[k]^{\oplus a_{Ick}},
 \qquad a_{Ick}\in\N.
\end{equation}
Every label occurs in such a full-word complex.  Indeed, the
flag-generated definition allows blocks of a single color,
and refining these blocks gives a flag bundle whose direct
image contains the constant complex as a direct summand.
At $v=1$, Lusztig's realization gives
\begin{equation}\label{eq:word-basis-coefficient}
 b_c(I)=\sum_k a_{Ick};
\end{equation}
see \cite[\S\S3, 10]{Lusztig91}.

\begin{lemma}\label{lem:label-parity}
For each label $c$ there is a parity $\kappa_c\in\Z/2\Z$
such that
\[
 a_{Ick}\ne0\quad\Longrightarrow\quad
 k-r_I\equiv\kappa_c\pmod2.
\]
\end{lemma}

\begin{proof}
For two words $I,J$ of content $\mathbf d$, consider
\[
 Z_{IJ}=\widetilde{\mathcal F}_I
                  \times_E\widetilde{\mathcal F}_J.
\]
The diagonal $G$-orbits in $\mathcal F_I\times\mathcal F_J$
are indexed by the relative positions of the two flags at
each vertex.  Above such an orbit, the projection from
$Z_{IJ}$ is the vector bundle of arrow maps preserving both
flags.  Each double-flag orbit projects to the first flag
variety with a Schubert cell as fiber.  Bruhat cells in the
first flag variety trivialize this affine bundle.  It follows
that each stratum has Borel--Moore homology in even degrees
only.  Order the finitely many relative positions so that
successive unions are closed.  Their inverse images give
a closed filtration of $Z_{IJ}$, and the Borel--Moore exact
sequences imply
\begin{equation}\label{eq:double-flag-evenness}
 H^{\BM}_{2j+1}(Z_{IJ},\Q)=0\qquad(j\in\Z).
\end{equation}

Proper adjunction and exceptional base change, followed by
the smoothness of the two incidence varieties, give
\begin{equation}\label{eq:hom-bm}
 \Hom^p_{D^b_c(E)}(L_I,L_J)
 \simeq H^{\BM}_{r_I+r_J-p}(Z_{IJ},\Q).
\end{equation}
More explicitly, the derived Hom complex is
$R\Gamma(Z_{IJ},\omega_{Z_{IJ}}[-r_I-r_J])$, where
$\omega_{Z_{IJ}}$ denotes the dualizing complex.  If
$P_c[k]$ occurs in $L_I$ and $P_c[l]$ occurs in $L_J$,
the identity of $P_c$, together with the two summand maps,
gives a nonzero element of $\Hom^{k-l}(L_I,L_J)$.
By \eqref{eq:double-flag-evenness} and \eqref{eq:hom-bm},
$r_I+r_J-k+l$ is even.  This is equivalent to
$k-r_I\equiv l-r_J\pmod2$, as required.
\end{proof}

For $y\in E^*$ write
\[
 G_y=\{g\in G:gy=y\},\qquad
 L_y=(T_y(Gy))^\perp\subset E.
\]
If $X=(x,y)$ has an open orbit, the moment equation places
$GX$ in the conormal bundle to $Gy\subset E^*$.  This bundle
is irreducible of dimension $\dim E$, equal to $\dim GX$.
The orbit $GX$ is therefore open in that bundle.  Its fiber
over $y$ is
\begin{equation}\label{eq:linear-conormal-open-orbit}
 O_X=G_yx,
\end{equation}
which is open in the entire linear space $L_y$.
Moreover, differentiating
$\lambda(t)y=ty$ shows that $y\in T_y(Gy)$, and hence
$L_y\subseteq f_y^{-1}(0)$.

\begin{lemma}\label{lem:absolute-row}
Suppose that $X=(x,y)$ has an open orbit, and write
$s_X=\dim L_y$.  There is a local system $\mathcal L_{X,c}$
on $O_X$, possibly zero, such that
\[
 (\phi_{f_y}P_c)|_{O_X}\simeq\mathcal L_{X,c}[s_X].
\]
If $n_{X,c}=\operatorname{rank}\mathcal L_{X,c}$, then the
transition coefficient $m_{X,c}=[b_c]\rho_X$ satisfies
\begin{equation}\label{eq:absolute-row-rank}
 m_{X,c}=(-1)^{\kappa_c+s_X}n_{X,c},
 \qquad n_{X,c}=|m_{X,c}|.
\end{equation}
\end{lemma}

\begin{proof}
First, equivariance implies
\begin{equation}\label{eq:linear-conormal-support}
 \operatorname{supp}(\phi_{f_y}P_c)\subseteq L_y.
\end{equation}
Here the vanishing-cycle complex is extended by zero from
$f_y^{-1}(0)$ to $E$.  To verify the assertion at a point
$z\notin L_y$, choose $\xi\in\operatorname{Lie}G$ for which
$\langle[\xi,z],y\rangle\ne0$. The local analytic action map
\[
 (t,w)\longmapsto\exp(t\xi)w
\]
is smooth.  Equivariance makes the pullback of $P_c$ constant
in the $t$-direction.  By the inverse function theorem,
$(t,w)\mapsto(f_y(\exp(t\xi)w),w)$ is a local coordinate change
near $(0,z)$.  In these coordinates the function is the
first projection, and the complex is pulled back from the
second factor.  Its vanishing cycles vanish.  Smooth base change proves
\eqref{eq:linear-conormal-support}.

The complex $\phi_{f_y}P_c$ is perverse.  By
\eqref{eq:linear-conormal-support}, it can be regarded as a
perverse sheaf on the closed subspace $L_y$.  Its restriction
to the open subset $O_X$ is still perverse, and
$G_y$-equivariance makes its cohomology sheaves local systems
there.  Since $O_X$ is smooth of dimension $s_X$, the
restriction is a local system shifted by $s_X$.  In
particular,
\begin{equation}\label{eq:cycle-stalk-rank}
 \chi\bigl((\phi_{f_y}P_c)_x\bigr)
 =(-1)^{s_X}n_{X,c}.
\end{equation}

Applying Lemma~\ref{lem:word-identity} to
\eqref{eq:word-decomposition}, and using
Lemma~\ref{lem:label-parity}, gives
\begin{align*}
 \rho_X(I)
 &=\sum_{c,k}a_{Ick}(-1)^{k-r_I}
                    \chi\bigl((\phi_{f_y}P_c)_x\bigr)\\
 &=\sum_c(-1)^{\kappa_c}
                    \chi\bigl((\phi_{f_y}P_c)_x\bigr)b_c(I).
\end{align*}
Chevalley words span the enveloping algebra.  Thus this
identity of evaluations identifies the coefficients
of $\rho_X$ in the specialized upper basis.  Equation
\eqref{eq:cycle-stalk-rank} proves
\eqref{eq:absolute-row-rank}.
\end{proof}

\subsection{Rigid direct sums}

Define the absolute row of a rigid module $X$ by
\[
 a_X=\sum_c|m_{X,c}|b_c=\sum_c n_{X,c}b_c.
\]

\begin{proposition}\label{prop:absolute-product}
If $U$, $V$, and $U\oplus V$ are rigid nilpotent
$\Pi$-modules, then
\begin{equation}\label{eq:absolute-product}
 a_{U\oplus V}=a_Ua_V.
\end{equation}
\end{proposition}

\begin{proof}
Choose graded spaces $D_U,D_V$ and write
\[
 x_0=x_U\oplus x_V,\qquad y_0=y_U\oplus y_V,
 \qquad D=D_U\oplus D_V.
\]
Consider the cocharacter
$\eta(t)=1_{D_U}\oplus t1_{D_V}$. It fixes both $x_0$
and $y_0$ and gives a decomposition
\[
 E=E_{<0}\oplus E_0\oplus E_{>0},\qquad
 E_0=\Rep(Q,\dim U)\times\Rep(Q,\dim V).
\]
In block notation its action on an arrow is
\[
 \begin{pmatrix}u&b\\c&v\end{pmatrix}
 \longmapsto
 \begin{pmatrix}u&t^{-1}b\\tc&v\end{pmatrix}.
\]
Thus the attracting space for $t\to0$ is
$E^+=E_0\oplus E_{>0}$, whose arrow maps preserve $D_V$.
Let $i:E^+\hookrightarrow E$ be the inclusion and
$p:E^+\to E_0$ the limit map.  The two factors of $p$ are
the quotient $D_U$ and the subspace $D_V$, in that order.

The functor $p_!i^*$ is Lusztig's unnormalized restriction
functor.  By \cite[Proposition 4.2(a)]{Lusztig91}, it has
a finite direct-sum decomposition
\begin{equation}\label{eq:restriction-decomposition}
 p_!i^*P_c\simeq
 \bigoplus_{a,b,k}(P_a\boxtimes P_b)[k]^{\oplus r^k_{ab;c}},
 \qquad r^k_{ab;c}\in\N.
\end{equation}
The usual quantum normalization changes this functor by a
shift depending only on the two dimension vectors.  Hence
\cite[Proposition 10.23]{Lusztig91} gives, after
specialization at $v=1$,
\begin{equation}\label{eq:restriction-product-coefficient}
 [b_c](b_ab_b)=\sum_k r^k_{ab;c}.
\end{equation}
The block description also identifies this
attracting functor in \cite[Proposition 2.10]{FLX}.

Put $h=f_{y_0}$ and define
$h^0(z_U,z_V)=f_{y_U}(z_U)+f_{y_V}(z_V)$ on $E_0$. The function $h$
is $\eta$-invariant and $h|_{E^+}=h^0p$.  Write $i_0,p_0$
for the restrictions
\[
 i_0:E^+\cap h^{-1}(0)\hookrightarrow h^{-1}(0),\qquad
 p_0:E^+\cap h^{-1}(0)\longrightarrow(h^0)^{-1}(0).
\]
Descombes'
commutation theorem gives
\begin{equation}\label{eq:hyperbolic-vanishing}
 (p_0)_!i_0^*\phi_hP_c
 \simeq\phi_{h^0}(p_!i^*P_c).
\end{equation}
The action is algebraic, $h$ is invariant, and $P_c$ is
$\eta$-equivariant, so \cite[Proposition~3.2]{Des} applies
with the compactly supported attracting functor $p_!i^*$.

We compute the total cohomology dimension of both sides at
$x_0$.  The left stalk is
\[
 R\Gamma_c\bigl(x_0+E_{>0},\,
                    (\phi_hP_c)|_{x_0+E_{>0}}\bigr).
\]
By \eqref{eq:linear-conormal-support}, its possible support
is the affine space
\[
 F=x_0+(E_{>0}\cap L_{y_0}).
\]
Since $U\oplus V$ is rigid,
$O=G_{y_0}x_0$ is open in $L_{y_0}$.  Its complement is
closed in $L_{y_0}$ and invariant under $\eta$, because
$\eta(\C^*)\subseteq G_{y_0}$.  Every point of $F$ tends
to $x_0$ as $t\to0$.  If such a point belonged to the
complement, closedness would force $x_0$ to belong to it.
Consequently, $F\subseteq O$.

Put $s_0=\dim L_{y_0}$ and $r=\dim F$.  By
Lemma~\ref{lem:absolute-row}, the restriction to $F$ is
a local system of rank $n_{U\oplus V,c}$ shifted by $s_0$.
This local system is constant, since $F$ is a complex
affine space.  Thus the left stalk of
\eqref{eq:hyperbolic-vanishing} is isomorphic to
\[
 \Q^{\oplus n_{U\oplus V,c}}[s_0-2r],
\]
and its total cohomology dimension is $n_{U\oplus V,c}$.

For the right stalk, the perverse-normalized
Thom--Sebastiani isomorphism yields
\begin{equation}\label{eq:thom-sebastiani-stalk}
 \bigl(\phi_{h^0}(P_a\boxtimes P_b)\bigr)_{(x_U,x_V)}
 \simeq
 (\phi_{f_{y_U}}P_a)_{x_U}
       \otimes (\phi_{f_{y_V}}P_b)_{x_V}.
\end{equation}
This is the restriction of Thom--Sebastiani to
$f_{y_U}^{-1}(0)\times f_{y_V}^{-1}(0)$ inside
$(h^0)^{-1}(0)$; both points lie in these zero fibers.
See \cite[\S3.1, (3.4)--(3.5)]{Des}.  By
Lemma~\ref{lem:absolute-row}, the two factors in
\eqref{eq:thom-sebastiani-stalk} each have cohomology in a
single degree, of dimensions $n_{U,a}$ and $n_{V,b}$.
The direct-sum decomposition
\eqref{eq:restriction-decomposition} therefore shows that
the total dimension of the right stalk is
\[
 \sum_{a,b,k}r^k_{ab;c}\,n_{U,a}n_{V,b}.
\]
Comparing the two sides gives
\[
 n_{U\oplus V,c}
 =\sum_{a,b}\left(\sum_k r^k_{ab;c}\right)n_{U,a}n_{V,b}.
\]
Together with \eqref{eq:restriction-product-coefficient},
this is the coefficient identity for
\eqref{eq:absolute-product}.
\end{proof}

\section{Finite word categories and extremal matrix coefficients}\label{sec:endpoints}

Extremal highest weight modules give the ambient basis support for a finite word category and a coefficient-preserving reduction to such a category.

\subsection{Extremal submodules}
Let $W$ be the Weyl group, with simple reflections $s_i$. For a dominant integral weight $\lambda=\sum_i\lambda_i\omega_i$, let $I_\lambda$ be the injective hull of $\bigoplus_i S_i^{\lambda_i}$ in the category of locally nilpotent $\Pi$-modules. Local nilpotency means that each vector is annihilated by all paths of sufficiently large length. Fix an identification
\[
 I_\lambda=\bigoplus_i I_{\omega_i}^{\lambda_i}.
\]
The corrected \cite[Theorem~4.15]{ST} provides this hull and the following description.

For each $\sigma\in W$, there is a unique submodule
\[
       I_{\lambda,\sigma}\subset I_\lambda,
       \qquad \dim I_{\lambda,\sigma}=\lambda-\sigma\lambda.
\]
Uniqueness holds inside the fixed hull. These finite nilpotent submodules form a directed system under Bruhat order and their union is $I_\lambda$; see \cite[Propositions~4.9, 4.11--4.12 and Lemma~4.14]{ST}.

Let $L(\lambda)$ be the integrable highest weight module, with highest vector $u_\lambda$. Write $u_{\sigma\lambda}$ for its normalized extremal vector and
\[
                  L_\sigma(\lambda)=U(\mathfrak n^+)u_{\sigma\lambda}
\]
for the corresponding Demazure module. The quiver Grassmannian realization gives
\begin{equation}\label{eq:constructible-highest}
 L(\lambda)\ \subset\
       \bigoplus_{\mathbf d}
       \operatorname{CF}\bigl(\Gr_\Pi(\mathbf d,I_\lambda)\bigr),
\end{equation}
Here $\Gr_\Pi(\mathbf d,I_\lambda)$ parametrizes submodules
of dimension $\mathbf d$, $\operatorname{CF}$ denotes rational
constructible functions, and the Chevalley operators are Euler
integrals over one-step submodule incidences. The function
$u_\lambda$ is $1$ at the zero submodule. By
\cite[Corollaries~6.3--6.4]{ST}, incidences with fixed dimensions
lie in a sufficiently deep finite extremal submodule and are
finite dimensional. The realization and its operator
normalization are \cite[(6.2), Proposition~6.7 and
Theorem~6.8]{ST}.

Fix a reduced expression $\sigma=s_{i_1}\cdots s_{i_r}$ and put
\[
 \sigma_{\leq k}=s_{i_1}\cdots s_{i_k},\qquad
 V_k=I_{\omega_{i_k},\sigma_{\leq k}}\subset I_{\omega_{i_k}}.
\]
For each vertex $j$ occurring in the expression, let
$k_j=\max\{k:i_k=j\}$ and define
\[
 P_\sigma=\bigoplus_j V_{k_j},\qquad
 \cC_\sigma=\Fac(P_\sigma),\qquad
 T=\bigoplus_{k=1}^r V_k.
\]
Here $\add M$ consists of summands of finite direct sums of $M$,
and $\Fac M$ consists of quotients of those finite direct sums.
Extremal uniqueness and \cite[\S2.4 and Corollary~9.2]{GLS11}
identify the $V_k$ with the standard iterated-socle modules.
In the convention of that paper,
$\cC_\sigma=\cC_{\sigma^{-1}}^{\mathrm{GLS}}$.
The category is extension closed and Frobenius; its
projective-injectives are $\add P_\sigma$, and its stable category
is Hom-finite and $2$-Calabi--Yau. The object $T$ is basic
cluster-tilting and defines the standard word seed
\cite[Theorems~2.8--2.10]{GLS11}.

The last-occurrence summands satisfy
\[
 \dim V_{k_j}
     =\omega_j-s_{i_1}\cdots s_{i_{k_j}}\omega_j
     =\omega_j-\sigma\omega_j.
\]
Every reflection following $k_j$ fixes $\omega_j$, which gives
the last equality. Embed each copy of $V_{k_j}$ in the corresponding
copy of $I_{\omega_j}$ in the fixed decomposition of $I_\lambda$.
Their direct sum has dimension $\lambda-\sigma\lambda$.
For an omitted vertex, $\sigma\omega_j=\omega_j$ and its extremal
submodule is zero. Uniqueness inside $I_\lambda$ therefore gives
\begin{equation}\label{eq:extremal-frozen}
              I_{\lambda,\sigma}
                   =\bigoplus_j V_{k_j}^{\lambda_j}.
\end{equation}

\subsection{The two evaluation maps}
Let $F$ belong to a dual weight space of $L(\lambda)$ and extend it by zero to the other weights. Define two functionals on $U(\nminus)$ by
\begin{align}
 A_\lambda(F)(u)&=F(u u_\lambda),\label{eq:endpoint-A}\\
 B_{\lambda,\sigma}(F)(u)&=F(\tau(u)u_{\sigma\lambda}),\label{eq:endpoint-B}
\end{align}
where $\tau$ is the anti-isomorphism satisfying
\[
       \tau(f_{i_1}\cdots f_{i_h})=e_{i_h}\cdots e_{i_1}.
\]
Write $*$ for the word-reversing anti-involution and $\vee$ for
the Chevalley isomorphism $f_i\mapsto e_i$. Then
$\tau(u)=(u^*)^\vee$. The same symbol $*$ denotes its induced
involution on crystal labels.
For a submodule $K\subset I_{\lambda,\sigma}$, let $F_K$ be evaluation at $K$ in \eqref{eq:constructible-highest}.

\begin{lemma}[Endpoint flag identities]\label{lem:endpoint-flags}
For every such $K$,
\[
 A_\lambda(F_K)=\varphi_K,
 \qquad
 B_{\lambda,\sigma}(F_K)=\varphi_{I_{\lambda,\sigma}/K}.
\]
Both identities have coefficient $1$ with the normalizations above.
\end{lemma}
\begin{proof}
The lowering operators in \eqref{eq:constructible-highest} integrate over submodules with a prescribed simple quotient. Thus evaluation of $f_{i_1}\cdots f_{i_h}u_\lambda$ at $K$ is the Euler characteristic of its top-first flags, proving the first identity.

The function representing $u_{\sigma\lambda}$ is the indicator of the single point $I_{\lambda,\sigma}$. The divided-power order is
\[
 u_{\sigma\lambda}=f_{i_1}^{(a_1)}\cdots f_{i_r}^{(a_r)}u_\lambda,
 \qquad
 a_k=\langle s_{i_{k+1}}\cdots s_{i_r}\lambda,
                         \alpha_{i_k}^{\vee}\rangle.
\]
Reducedness and dominance give $a_k\geq0$. The operators act from the right, so the intermediate extremal submodules correspond to suffixes of the reduced expression. Every such suffix is below $\sigma$ in Bruhat order, and extremal uniqueness places its module inside $I_{\lambda,\sigma}$. At a step of color $i$ and length $a$, the quotient is supported at $i$ and is semisimple. Its full flag variety has Euler characteristic $a!$. The denominator in $f_i^{(a)}$ cancels this factor. Induction from $u_\lambda(0)=1$ gives the value $1$ at the unique endpoint.

The raising operators in \eqref{eq:endpoint-B} integrate over supermodules of $K$ terminating at this endpoint. The assignment $K'\mapsto K'/K$ identifies their incidences with flags of $I_{\lambda,\sigma}/K$. For two colors, the order is explicit:
\[
 (e_j e_i u_{\sigma\lambda})(K)=
 \int_{\substack{K\subset K'\subset I_{\lambda,\sigma}\\
        K'/K\simeq S_j,\ I_{\lambda,\sigma}/K'\simeq S_i}}
               1\,d\chi.
\]
The quotient flag has top $i$ and bottom $j$. Iterating the
same incidence calculation gives the top-first order for every
word and proves the second identity.
\end{proof}

Let $\cB(\lambda)$ index the specialized lower global basis
$G_\lambda^\low(b)$ of $L(\lambda)$, and let $\xi_b$ be its dual
functional:
$\xi_b(G_\lambda^\low(b'))=\delta_{b,b'}$.
Let $\cB_\sigma(\lambda)$ be the lower basis labels in
$L_\sigma(\lambda)$.

\begin{lemma}[Upper basis compatibility]\label{lem:endpoint-bases}
There are injective maps of labels $j_\lambda$ and $j^\vee_{\sigma\lambda}$ on $\cB(\lambda)$ and $\cB_\sigma(\lambda)$, respectively, such that
\begin{align}
 A_\lambda(\xi_b)&=b_{j_\lambda(b)},\label{eq:A-basis}\\
 B_{\lambda,\sigma}(\xi_b)&=
 \begin{cases}
 b_{*j^\vee_{\sigma\lambda}(b)},&b\in\cB_\sigma(\lambda),\\
 0,&b\notin\cB_\sigma(\lambda).
 \end{cases}\label{eq:B-basis}
\end{align}
All displayed nonzero coefficients are exactly $1$.
\end{lemma}
\begin{proof}
Let $(\, ,\,)_\lambda$ be the symmetric contravariant form with
$(u_\lambda,u_\lambda)_\lambda=1$ and with $e_i$ adjoint to $f_i$.
The vector $G_\lambda^\up(b)$ representing $\xi_b$ satisfies
$\xi_b(z)=(G_\lambda^\up(b),z)_\lambda$. Consequently
\begin{align*}
 A_\lambda(\xi_b)(u)
   &=(G_\lambda^\up(b),u u_\lambda)_\lambda,\\
 B_{\lambda,\sigma}(\xi_b)(u)
   &=(G_\lambda^\up(b),\tau(u)u_{\sigma\lambda})_\lambda\\
   &=(u_{\sigma\lambda},uG_\lambda^\up(b))_\lambda.
\end{align*}
These are the specializations of the integral quantum matrix
coefficients in \cite[Definitions~3.40, 3.43 and
Propositions~3.44, 3.46]{KO}. The second uses
$\tau(u)=(u^*)^\vee$, which supplies the star in
\eqref{eq:B-basis}. The label maps are injective by
\cite[Propositions~3.16, 3.44]{KO}. Demazure compatibility of
the lower basis, \cite[Proposition~3.34]{KO}, gives the displayed
kernel. All identities specialize in the integral graded dual,
and the nonzero coefficients in \cite[Proposition~3.46]{KO}
are $1$.
\end{proof}

To specify the subalgebra in the next statement, let
\begin{align*}
 \mathcal A_{\sigma,v}
   &=A_q[N_-(\sigma)]\otimes_{\Q(q)}\Q(v)\\
   &=(*U_q^-(\sigma))\otimes_{\Q(q)}\Q(v)
\end{align*}
in the notation of \cite[Definition~3.26]{KO}. Here
$U_q^-(\sigma)$ is the quantum unipotent subalgebra of the
negative half defined in \cite[\S3.3]{KO}. Let $\mathcal A_\sigma$
be the specialization at $v=1$ of the upper-basis integral
graded-dual form of $\mathcal A_{\sigma,v}$.
It is a subalgebra of $\mathcal A$, by
\cite[Proposition~3.27, Definition~3.28 and Theorem~3.29]{KO};
its quantum cluster structure is \cite{GLSQuantum}.

\begin{lemma}[Ambient support]\label{lem:ambient-support}
For every $J\in\cC_\sigma$, the expansion of $\varphi_J$ in the ambient specialized upper global basis is supported on the upper basis subset of the nonlocalized word algebra $\mathcal A_\sigma$. Hence the absolute value of that expansion also belongs to $\mathcal A_\sigma$.
\end{lemma}
\begin{proof}
The factor-category description supplies a surjection $I_{\mu,\sigma}\twoheadrightarrow J$ for some dominant $\mu$. Let $K$ be its kernel. The second identity of Lemma~\ref{lem:endpoint-flags} gives $\varphi_J=B_{\mu,\sigma}(F_K)$. Expand $F_K$ in the finite dual weight basis $\{\xi_b\}$. By \eqref{eq:B-basis}, every surviving upper label is $*j^\vee_{\sigma\mu}(b)$ for a Demazure label. Their union is the basis subset of the word subalgebra by \cite[Definition~3.28 and Theorem~3.48]{KO}, in the same transpose convention. Its compatibility with the ambient upper basis is also \cite[Theorems~4.22, 4.26]{Kimura}. Taking absolute values changes only the scalar coefficients in this finite basis expansion.
\end{proof}

\subsection{A rigid quotient containing all relevant labels}
\begin{proposition}\label{prop:rigid-quotient}
Let $X$ be any finite dimensional nilpotent rigid $\Pi$-module of dimension $\mathbf d$. There are $\lambda,\sigma$ and an embedding
\[
             0\longrightarrow X\longrightarrow V=I_{\lambda,\sigma}
                       \longrightarrow Y\longrightarrow0
\]
such that $Y\in\cC_\sigma$ is rigid and
\begin{equation}\label{eq:whole-weight}
              L(\lambda)_{\lambda-\mathbf d}
                         \subset L_\sigma(\lambda).
\end{equation}
The nonzero upper basis coefficients of $\varphi_X$ and $\varphi_Y$ are in bijection, with identical signed values.
\end{proposition}
\begin{proof}
Write $\soc X$ for the sum of the simple submodules of $X$.
Choose $\lambda_i\geq\dim\Hom_\Pi(S_i,X)$, embed $\soc X$ into
$\soc I_\lambda$, and extend the embedding to $X\to I_\lambda$
by injectivity in the locally nilpotent category. Its kernel
intersects $\soc X$ trivially. Every nonzero submodule of a
finite-length module has nonzero socle, so the map is injective.

The directed union of the extremal submodules contains $X$,
so $X\subset I_{\lambda,\sigma_0}$ for some $\sigma_0$.
Choose a basis of the finite-dimensional space
$L(\lambda)_{\lambda-\mathbf d}$. The Demazure modules form a
directed union equal to $L(\lambda)$, so its finitely many basis
vectors lie in one $L_{\sigma_1}(\lambda)$. Choose a common
Bruhat upper bound $\sigma$ of $\sigma_0,\sigma_1$.
Both $X\subset I_{\lambda,\sigma}$ and \eqref{eq:whole-weight}
then hold. This is the whole-weight-space construction of
\cite[Lemma~4.14]{ST}.

By \eqref{eq:extremal-frozen}, $V\in\add P_\sigma$ and its
quotient $Y$ belongs to $\cC_\sigma$. This category is extension
closed: every ambient extension of two of its objects remains
in the category. Its relative and ambient first extension
groups therefore agree. Relative projective-injectivity gives
\begin{equation}\label{eq:relative-ext}
                 \Ext^1_\Pi(V,Y)=\Ext^1_\Pi(Y,V)=0.
\end{equation}
Write $\iota:X\to V$ and $\pi:V\to Y$ for the maps. For any $f:X\to Y$, the vanishing of $\Ext^1_\Pi(X,X)$ gives a lift $h:X\to V$ with $\pi h=f$. The second vanishing in \eqref{eq:relative-ext} extends $h$ to $k:V\to V$ with $k\iota=h$. Thus $\pi k$ extends $f$, and
\[
                    \Hom_\Pi(V,Y)\longrightarrow\Hom_\Pi(X,Y)
\]
is surjective. The long exact sequence for $\Hom_\Pi(-,Y)$ and the first vanishing in \eqref{eq:relative-ext} now give $\Ext^1_\Pi(Y,Y)=0$.

Finally expand $F_X=\sum_b c_b\xi_b$ in the dual of the weight space in \eqref{eq:whole-weight}. By Demazure compatibility every label in that weight belongs to $\cB_\sigma(\lambda)$. Lemmas~\ref{lem:endpoint-flags} and \ref{lem:endpoint-bases} give
\[
       \varphi_X=\sum_b c_b b_{j_\lambda(b)},
       \qquad
       \varphi_Y=\sum_b c_b b_{*j^\vee_{\sigma\lambda}(b)}.
\]
Both label maps are injective on this whole weight space, so
the nonzero signed coefficients correspond with their multiplicities.
\end{proof}

\section{Finite word categories and a Hall chamber}
\label{sec:finite-hall}

Fix the reduced expression for \(\sigma\), the category
\(\cC_\sigma\), and its standard cluster-tilting object \(T\)
from Section~\ref{sec:endpoints}.  Order the indecomposable
summands as
\[
 T=T_1\oplus\cdots\oplus T_{n+f},
\]
with the \(n\) nonprojective summands first and the \(f\)
projective-injective summands last. Their coordinates are called
mutable and frozen, respectively. Put
\[
 E_T=\End_\Pi(T)^{\mathrm{op}},\qquad
 A=\End_{\underline{\cC_\sigma}}(T)^{\mathrm{op}}.
\]
Here \(\underline{\cC_\sigma}\) is the quotient by morphisms
factoring through \(\add P_\sigma\), the projective-injective
objects.  Its suspension \(J[1]\) is represented by the cokernel
of an embedding \(J\hookrightarrow I\) with
\(I\in\add P_\sigma\).  Write
\(D_{\mathrm{vec}}V=\Hom_\C(V,\C)\).
The stable category is Hom-finite and \(2\)-Calabi--Yau:
\[
 D_{\mathrm{vec}}\Hom_{\underline{\cC_\sigma}}(U,V)
   \simeq\Hom_{\underline{\cC_\sigma}}(V,U[2])
\]
functorially in \(U,V\).  In particular \(A\) is finite
dimensional.  An object \(R\in\cC_\sigma\) is
cluster-tilting when
\[
 \add R
 =\{J\in\cC_\sigma:\Ext^1_{\cC_\sigma}(R,J)=0\}
 =\{J\in\cC_\sigma:\Ext^1_{\cC_\sigma}(J,R)=0\}.
\]
The object \(T\) has this property
\cite[Theorems 2.8--2.10]{GLS11}.  Inside a Hom space of the
stable category, an object denotes its image in that category.

Put \(H_T=(\dim\Hom_\Pi(T_i,T_j))_{i,j}\).
This is the Cartan matrix of \(E_T\), which has finite
global dimension \cite[Section 1.4]{GLSChar}.
Finite projective resolutions express the simple classes
in the projective classes, so \(H_T\) is invertible over \(\Z\).
Let \(S_i^T\) be the simple head of the projective
\(E_T\)-module \(\Hom_\Pi(T,T_i)\).  The extended exchange
matrix \(B\), with all rows and the first \(n\) columns, and
the skew-symmetric matrix \(L\) are
\begin{align*}
 B_{ij}&=\dim\Ext^1_{E_T}(S_j^T,S_i^T)
           -\dim\Ext^1_{E_T}(S_i^T,S_j^T),\qquad j\leq n,\\
 L_{ij}&=\dim\Hom_\Pi(T_i,T_j)-\dim\Hom_\Pi(T_j,T_i).
\end{align*}
Thus \(B_{ij}\) counts arrows \(j\to i\) minus arrows
\(i\to j\) in the quiver of \(E_T\).  We identify the full
exponent lattice with \(\mathsf M=\Z^{n+f}\), and write
\(a_{\mathrm{mut}}\) for the first \(n\) coordinates of
\(a\in\mathsf M\).  The vectors \(\varepsilon_i\),
\(1\leq i\leq n\), denote the standard basis of \(\Z^n\).
The compatibility constant is \(2\). To verify it, let
\(D_T\) be the matrix whose \(j\)-th column is \(\dim T_j\),
and let \(C=(c_{ij})\) be the symmetric Cartan matrix.
The Ringel matrix of \(E_T\) is \(H_T^{-\mathsf T}\),
and its mutable columns form \(B\)
\cite[Section 1.4 and Section 2.2(vii)]{GLSChar}:
\[
 B=H_T^{-\mathsf T}\binom{\mathrm{Id}_n}{0}.
\]
The two exchange exact sequences at each mutable summand
give \(D_TB=0\) \cite[Proposition 7.10(4)]{KO}.
Since \(T\) is rigid, the preprojective Hom--Ext formula
\cite[Lemma 2.1]{GLS11} gives
\(H_T+H_T^{\mathsf T}=D_T^{\mathsf T}CD_T\).
Thus \(L=2H_T-D_T^{\mathsf T}CD_T\), and
\begin{equation}
 B^{\mathsf T}L=(2\,\mathrm{Id}_n,0).
 \label{eq:full-compatibility}
\end{equation}
In particular, \(B\) is injective.  Set \(x_i=\varphi_{T_i}\)
and \(x^a=\prod_{i=1}^{n+f}x_i^{a_i}\) for \(a\in\mathsf M\),
viewed in the Laurent field of the initial seed.

For \(J\in\cC_\sigma\), choose a short exact sequence
\begin{equation}
 0\longrightarrow T^{(1)}\longrightarrow T^{(0)}
     \longrightarrow J\longrightarrow0,
 \qquad T^{(0)},T^{(1)}\in\add T,
 \label{eq:full-index-presentation}
\end{equation}
whose last map is a right \(\add T\)-approximation: every map
from an object of \(\add T\) to \(J\) factors through it.
To construct it, choose \(0\to K\to I\to J\to0\) in
\(\cC_\sigma\) with \(I\in\add P_\sigma\), and adjoin an
evaluation map \(T^{\oplus m}\to J\) from a basis of
\(\Hom_\Pi(T,J)\).  The resulting epimorphism from
\(T^{(0)}=I\oplus T^{\oplus m}\) is a right approximation.
Its kernel fits into
\[
 0\longrightarrow K\longrightarrow T^{(1)}
       \longrightarrow T^{\oplus m}\longrightarrow0,
\]
so extension closure places \(T^{(1)}\) in \(\cC_\sigma\).
The long exact Hom sequence gives
\(\Ext^1_{\cC_\sigma}(T,T^{(1)})=0\); hence
\(T^{(1)}\in\add T\).  Define the full index
\[
 g_J=\ind_TJ=[T^{(0)}]-[T^{(1)}]\in\mathsf M,
\]
where brackets denote multiplicity vectors in the ordered
summand basis.  Applying \(\Hom_\Pi(T,-)\) to
\eqref{eq:full-index-presentation} gives a length-one
projective resolution of \(\Hom_\Pi(T,J)\).
Writing \(h_J=(\dim\Hom_\Pi(T_k,J))_k\) as a column vector gives
\[
 H_Tg_J=h_J,\qquad g_J=H_T^{-1}h_J.
\]
The displayed vector is the extended index of
\cite[(6.7)--(6.10)]{GLSChar}.  In particular the index is
independent of the sequence.  Direct sums of sequences prove
its additivity; passing to the stable category gives its
mutable projection.

The finite-dimensional \(A\)-module
\[
 W_J=\Ext^1_{\cC_\sigma}(T,J)
     =\Hom_{\underline{\cC_\sigma}}(T,J[1])
\]
has dimension vector in \(\N^n\), indexed by the mutable
summands.  The standard object \(T\) is reachable, so the
character theorem \cite[(1.3) and Theorem 4]{GLSChar} applies
to every \(J\in\cC_\sigma\) and gives
\begin{equation}
 \varphi_J
   =x^{g_J}\sum_{d\in\N^n}
      \chi\bigl(\Gr_d(W_J)\bigr)x^{Bd}.
 \label{eq:actual-character}
\end{equation}
Here \(\Gr_d(W_J)\) is the projective variety of
submodules of dimension vector \(d\).  The sum is finite, and its
constant coefficient is one.  If \(J\) is rigid, then
\(\varphi_J=\rho_J\).
For a projective-injective summand \(J\) one has \(W_J=0\) and
\((g_J)_{\mathrm{mut}}=0\), while its full character is the
corresponding frozen monomial.

By Lemma~\ref{lem:ambient-support}, the ambient upper-basis
expansion of every \(\varphi_J\) is finite and belongs to the
nonlocalized word algebra \(\mathcal A_\sigma\).
We use its frozen localization in the triangular-basis and
scattering calculations below.

\subsection{The polynomial potential of the initial seed}

\begin{proposition}
\label{prop:polynomial-potential}
The algebra \(A\) is the ordinary Jacobian algebra of a finite
polynomial potential on the mutable standard-word quiver.
This potential is nondegenerate.  The initial seed is
injective-reachable, and its classical stability scattering
diagram agrees with its classical cluster scattering diagram.
\end{proposition}

\begin{proof}
The standard object \(T\) is dual to the standard object
in the submodule category used in \cite{BIRS}; see
\cite[Section 2.4]{GLS11}.  This duality reverses
endomorphisms, so \(A\) is the stable endomorphism algebra
in \cite[Section 6, Theorems 6.4--6.6]{BIRS}.  Those results
identify it with the completed Jacobian algebra of the
standard word potential.  The same opposite-algebra
presentation appears in \cite[Section 6.1 and Lemma 6.2]{GLSChar}.

Write \(\Gamma\) for its mutable quiver.  Horizontal arrows
join successive occurrences of one vertex and point in one
positional direction.  Nonhorizontal arrows join different
vertex types and point in the other positional direction.
Thus \(\Gamma\) has neither loops nor opposite pairs of
arrows.  The construction keeps separate labels for parallel
arrows of \(Q\).  Every term of the potential consists of two
nonhorizontal arrows and a nonempty horizontal path, and
therefore has length at least three.  The horizontal subquiver
is acyclic.  These observations apply also after simultaneous
reversal of the quiver and potential.

Give horizontal arrows degree zero and all other arrows
degree one.  The potential is a finite polynomial
homogeneous of degree two, and its derivative ideal is
homogeneous.  Let \(H_0\) be the largest length of a
horizontal path, with \(H_0=0\) for the empty quiver.
A path with \(m\) nonhorizontal arrows
has at most \(m+1\) horizontal stretches, so its length
\(\ell\) satisfies
\begin{equation}
 m\leq\ell\leq m+(m+1)H_0.
 \label{eq:potential-length-bound}
\end{equation}
Every homogeneous piece of the ordinary path algebra
is therefore finite dimensional, and the arrow-length
and nonhorizontal-degree filtrations are cofinal.

Let \(J_{\mathrm{cyc}}\) be the ordinary derivative ideal.
The degree-\(m\) piece of its closure in the completed
path algebra is exactly \((J_{\mathrm{cyc}})_m\).
Indeed, sufficiently long paths have no degree-\(m\)
component by \eqref{eq:potential-length-bound}, and
taking a homogeneous component preserves this ideal.
Writing \((\C\Gamma)_m\) for the degree-\(m\) path space,
we obtain
\[
 \widehat{\C\Gamma}/\overline{J_{\mathrm{cyc}}}
   \simeq\prod_{m\geq0}
      (\C\Gamma)_m/(J_{\mathrm{cyc}})_m.
\]
The left side is the finite-dimensional algebra \(A\).
Infinitely many nonzero factors on the right would contain
an infinite-dimensional direct sum.  Thus only finitely
many factors survive, the product equals the direct sum,
and the ordinary and completed Jacobian algebras coincide.

The potential is rigid by \cite[Theorem 6.5]{BIRS},
and hence nondegenerate.  For every finite reduced
word, \cite[Theorem 8.2.2 and Lemma 9.1.3]{QinBases}
provides a mutation sequence from the standard
seed to an injective seed.  The mutable leading
degrees of its variables are the negative coordinate
vectors up to permutation, with their frozen
corrections.  The initial seed is thus
injective-reachable.  Qin's comparison theorem
\cite[Theorems 1.2.4 and 6.3.1]{QinScat}, applied
to this finite-dimensional nondegenerate Jacobian
algebra, identifies the classical stability and
cluster diagrams.
\end{proof}

\subsection{The chamber of an arbitrary rigid completion}

All Hom spaces in presentation triangles in the next
proof are taken in \(\underline{\cC_\sigma}\).
For \(\theta\in\R^n\), a nonzero \(A\)-module \(U\)
is \(\theta\)-semistable if
\(\theta\cdot\dim U=0\) and
\(\theta\cdot\dim U'\leq0\) for every submodule
\(U'\subset U\).  Stability chambers are connected open
regions of weights with no nonzero semistable module.

\begin{lemma}
\label{lem:hall-chamber}
Let \(M\in\cC_\sigma\) be rigid.  There is a
cluster-tilting object \(R\in\cC_\sigma\) containing
every indecomposable summand of \(M\) and every
projective-injective summand of \(T\).
Let \(R_1,\ldots,R_n\) be its nonprojective summands,
and put
\[
 g_i=(g_{R_i})_{\mathrm{mut}},\qquad
 \mathscr K_R=
 \left\{\sum_{i=1}^n p_i g_i:p_i>0\right\}\subset\mathbb R^n.
\]
The \(g_i\) form an integral basis.  The cone
\(\mathscr K_R\) lies in an open stability chamber
with torsion-free class
\[
 \mathcal F=\Sub(W_R)
   =\{U:U\hookrightarrow W_R^k\text{ for some }k\in\N\}.
\]
For every \(J\in\add R\), classical scattering
transport from the initial positive chamber to this
chamber sends \(\varphi_J\) to \(x^{g_J}\).
\end{lemma}

\begin{proof}
Take the basic stable object with the same indecomposable
summands as the image of \(M\), and write it as
\(U\oplus P[1]\), where \(P\in\add T\) and \(U\) has no
summand in \(\add T[1]\).  Put
\(\mathsf H=\Hom_{\underline{\cC_\sigma}}(T,-)\), and
write \(\tau_A\) for the Auslander--Reiten translation of
\(A\)-modules.  The correspondence
\cite[Theorem 4.1]{AIR} gives the \(\tau_A\)-rigid pair
\((\mathsf H U,\mathsf H P)\):
\[
 \Hom_A(\mathsf H U,\tau_A\mathsf H U)=0,
 \qquad \Hom_A(\mathsf H P,\mathsf H U)=0.
\]
Choose an idempotent \(e\in A\) with
\(\add(Ae)=\add(\mathsf H P)\).  The second equality
implies \(e\mathsf H U=0\), and
\cite[Proposition 2.3(a)]{AIR} makes \(\mathsf H U\)
a \(\tau\)-rigid module over \(A/\langle e\rangle\).
Its Bongartz completion over this quotient is a
\(\tau\)-tilting module \(V\) containing \(\mathsf H U\)
\cite[Theorem 2.10]{AIR}.  Proposition 2.3(a) of the same
paper returns the support \(\tau\)-tilting pair
\((V,\mathsf H P)\) over \(A\), and Theorem 4.1 lifts it
to a stable cluster-tilting object containing
\(U\oplus P[1]\).

Choose representatives of its nonprojective summands
containing those of \(M\), and adjoin one copy of each
indecomposable projective-injective.  Stable isomorphisms between
nonprojective indecomposables lift to isomorphisms in this
Krull--Schmidt category: an endomorphism factoring through
projectives cannot be invertible, since its inverse would
make the object a summand of a projective.  It therefore lies
in the radical of the local endomorphism ring, so lifts of
stable inverse maps have invertible
composites.  Since stable first
extensions are the first extensions of the Frobenius
category, the resulting object \(R\) is cluster-tilting
and contains every required summand.  The indices of its
nonprojective summands form an integral basis by
\cite[Corollary 5.2]{AIR}.

Fix \(J\in\add R\) and a triangle
\[
 T'_1\longrightarrow T'_0\longrightarrow J
       \longrightarrow T'_1[1],
 \qquad T'_0,T'_1\in\add T.
\]
Applying \(\Hom(T,-)\) to the shifted triangle
and using the \(2\)-Calabi--Yau pairing gives the
injective copresentation
\begin{equation}
 0\longrightarrow W_J\longrightarrow I_1
        \xrightarrow{\alpha}I_0,
 \qquad
 I_j=D_{\mathrm{vec}}\Hom_{\underline{\cC_\sigma}}(T'_j,T)
       \quad(j=0,1).
 \label{eq:injective-copresentation}
\end{equation}
The leading zero follows from \(\Hom(T,T'_0[1])=0\).
The functorial identification
\[
 \Hom_A\bigl(W_R,D_{\mathrm{vec}}\Hom(T'_j,T)\bigr)
       =D_{\mathrm{vec}}\Hom(T'_j,R[1])
\]
shows that
\(\Hom_A(W_R,I_1)\to\Hom_A(W_R,I_0)\) is
surjective.  Its dual is the injection
\(\Hom(T'_0,R[1])\to\Hom(T'_1,R[1])\), whose kernel
vanishes because \(\Hom(J,R[1])=0\).

For \(U\subset W_R^k\), a map \(U\to I_0\)
extends to \(W_R^k\), by injectivity of \(I_0\),
and then lifts to \(I_1\).  Taking dimensions
in \eqref{eq:injective-copresentation} gives
\begin{equation}
 \dim\Hom_A(U,W_J)
       =-(g_J)_{\mathrm{mut}}\cdot\dim U.
 \label{eq:hall-hom-index}
\end{equation}
Here \(\dim\Hom_A(U,D_{\mathrm{vec}}\Hom(T'_j,T))\)
is the pairing of \(\dim U\) with the
multiplicity vector of \(T'_j\).
For \(J=R\), put \(C_\alpha=\operatorname{im}\alpha\).
Every map \(U\to C_\alpha\), viewed in \(I_0\),
lifts to \(I_1\).  The exact sequence
\[
 0\longrightarrow W_R\longrightarrow I_1
       \longrightarrow C_\alpha\longrightarrow0
\]
therefore implies
\begin{equation}
 \Ext_A^1(U,W_R)=0
       \quad\text{for every }U\in\mathcal F.
 \label{eq:submodule-ext-vanishing}
\end{equation}
The class \(\mathcal F\) is closed under submodules
and extensions.  To prove the latter, take an
extension with ends \(U',U''\in\mathcal F\),
choose embeddings \(U'\hookrightarrow W_R^a\)
and \(U''\hookrightarrow W_R^b\), and extend
the first map across the middle object \(E\)
using \eqref{eq:submodule-ext-vanishing}.
Combined with \(E\to U''\hookrightarrow W_R^b\),
it gives an embedding \(E\hookrightarrow W_R^{a+b}\).

For an arbitrary finite-dimensional \(A\)-module \(E\), choose
among its submodules \(K\) with \(E/K\in\mathcal F\) one of
minimal length. These
submodules form a nonempty set closed under
intersection, because
\[
 E/(K_1\cap K_2)\ \lhook\joinrel\longrightarrow\
                      E/K_1\oplus E/K_2.
\]
Thus \(K\) is contained in every admissible
kernel.  If \(K\to W_R\) had nonzero image,
quotienting \(E\) by its kernel would give
an extension of two objects of \(\mathcal F\),
and hence a smaller admissible kernel.
It follows that \(\Hom_A(K,W_R)=0\).
Since every object of \(\mathcal F\) embeds in a finite
sum of \(W_R\)'s, every map from \(K\) to an object of
\(\mathcal F\) vanishes.
We obtain the torsion pair
\begin{equation}
 \mathcal T=\{U:\Hom_A(U,W_R)=0\},\qquad
 \mathcal F=\Sub(W_R).
 \label{eq:actual-torsion-pair}
\end{equation}

Let \(\theta=\sum_i p_i g_i\) with all \(p_i>0\).
For \(0\ne U\in\mathcal F\), equation
\eqref{eq:hall-hom-index} gives
\[
 \theta(\dim U)
   =-\sum_i p_i\dim\Hom_A(U,W_{R_i})<0.
\]
Strictness follows from a nonzero component
of an embedding into a finite sum of \(W_R\)'s.
Write \(I_{j,i}\) for the term \(I_j\) of
\eqref{eq:injective-copresentation} with \(J=R_i\).
For \(0\ne U\in\mathcal T\), the kernel of
\(\Hom_A(U,I_{1,i})\to\Hom_A(U,I_{0,i})\)
is \(\Hom_A(U,W_{R_i})=0\), so
\(g_i\cdot\dim U\geq0\).
The pairings cannot all be zero since the
\(g_i\) are a basis.  Hence
\(\theta(\dim U)>0\).
The torsion decomposition now gives
\[
 \mathcal F=
 \{U:\theta(\dim U')\leq0
            \text{ for every submodule }U'\subset U\}.
\]
Indeed, an object outside \(\mathcal F\)
has a nonzero torsion submodule of positive
\(\theta\)-value.  A nonzero semistable object
would belong to \(\mathcal F\) and have
\(\theta\)-value zero, which is impossible.
This works on the entire full-dimensional
open cone \(\mathscr K_R\), placing it in a
chamber with the stated torsion pair.
We compute the transport.
Use the subobject-first convention for Hall
multiplication.  Let \(1_{\mathcal F}\) be
the Hall element of all objects of
\(\mathcal F\), and let
\(\operatorname{Gr}(W_J)\) record
submodules of \(W_J\), with their specified
inclusions.  The stack of maps
\[
 \{(U,h):U\in\mathcal F,\ h:U\to W_J\}
\]
has two descriptions.  Its kernel and image
belong to \(\mathcal F\).  Recording the
kernel and then the image with inclusion
gives
\[
 \operatorname{Map}(\mathcal F,W_J)
       =1_{\mathcal F}*\operatorname{Gr}(W_J).
\]
Conversely these extension data reconstruct
the map and its automorphisms.  Over the
stack of \(U\)'s of dimension \(d\), the
maps form a vector bundle of rank
\(-(g_J)_{\mathrm{mut}}\cdot d\), by
\eqref{eq:hall-hom-index}.  This also
follows on representation atlases from
the linear intertwining equations and
their constant-rank stratification.

Write \(t^2\) for the Hall weight of an
affine line, and let \(\sigma_c^{\mathrm H}\)
multiply charge-\(d\) terms by \(t^{2c\cdot d}\).
The descriptions give
\begin{equation}
 1_{\mathcal F}*\operatorname{Gr}(W_J)
   =\sigma_{-(g_J)_{\mathrm{mut}}}^{\mathrm H}
          (1_{\mathcal F}).
 \label{eq:hall-map-identity}
\end{equation}
In the extended Hall algebra
\cite[Section 10.4]{Bridgeland}, let \(a_d\) be homogeneous
of dimension vector \(d\), and let \(z^g\) be the formal
monomial with exponent \(g\in\mathsf M\).  Then
\[
 a_dz^g=t^{2g_{\mathrm{mut}}\cdot d}z^ga_d,
 \qquad
 z^ga=\sigma_{-g_{\mathrm{mut}}}^{\mathrm H}(a)z^g.
\]
Consequently \eqref{eq:hall-map-identity}
gives both identities
\begin{align}
 1_{\mathcal F}^{-1}z^{g_J}1_{\mathcal F}
   &=\operatorname{Gr}(W_J)z^{g_J},
       \label{eq:hall-backward}\\
 1_{\mathcal F}
    \bigl(\operatorname{Gr}(W_J)z^{g_J}\bigr)
       1_{\mathcal F}^{-1}
   &=z^{g_J}.
       \label{eq:hall-forward}
\end{align}
Equation (24) and the proof of Theorem 10.1
of \cite{Bridgeland} identify positive-to-\(\theta\)
transport with conjugation by \(1_{\mathcal F}\).
Thus \eqref{eq:hall-forward} is the positive-to-\(\theta\)
identity for every integral full index \(g_J\).

The Grassmannian element is regular and finite
in dimension vector.  Hall wall-crossing
and Euler integration
\cite[Sections 11.1--11.3]{Bridgeland} therefore
apply degree by degree to the adjoint action.
After integration and the substitution
\(d\mapsto Bd\), the original function is
exactly \eqref{eq:actual-character}.
All coordinates of \(g_J\) and \(Bd\),
including frozen coordinates, are retained.
One can first use independent charge variables and then make
the substitution. On full monomials the charge \(d\) acts by
\[
 \partial_d(x^a)=(a_{\mathrm{mut}}\cdot d)x^{a+Bd}.
\]
Let \(B_{\mathrm{mut}}\) be the first \(n\) rows of \(B\).
This matrix is skew-symmetric, so direct composition gives
\begin{align*}
 [\partial_d,\partial_e](x^a)
 &=\bigl((a_{\mathrm{mut}}\cdot e)d^{\mathsf T}B_{\mathrm{mut}}e
       -(a_{\mathrm{mut}}\cdot d)e^{\mathsf T}B_{\mathrm{mut}}d\bigr)
                x^{a+B(d+e)}\\
 &=(d^{\mathsf T}B_{\mathrm{mut}}e)\partial_{d+e}(x^a).
\end{align*}
This is the charge Lie action in \cite[Appendix~A.2]{QinScat},
so the substitution intertwines the scattering actions.
Injectivity of \(B\) prevents identification of charges.
Proposition~\ref{prop:polynomial-potential}
identifies this classical transport with
classical cluster transport, proving the lemma.
\end{proof}

\section{A finite-box estimate for the upper global basis}
\label{sec:finite-box}

We now use the localized ordinary quantum word algebra.
Its based torus has multiplication
\begin{equation}
 X^uX^w=v^{L(u,w)}X^{u+w},
 \qquad u,w\in\mathsf M,
 \label{eq:based-multiplication}
\end{equation}
and bar involution \(\overline v=v^{-1}\),
\(\overline{X^u}=X^u\), reversing multiplication.
Fix a positive integer \(\kappa\) sufficient for the root
extensions below.  Coefficients lie in
\(\Q[v^{\pm1/\kappa}]\), or in its fraction field when
specified, and degrees are measured in \(v\).
For \(d\in\N^n\), put \(Y^d=X^{Bd}\).
Compatibility gives
\begin{equation}
 L(Bd,a)=2 a_{\mathrm{mut}}\cdot d,
 \qquad
 L(a,Bd)=-2 a_{\mathrm{mut}}\cdot d.
 \label{eq:pairing-with-charge}
\end{equation}
A series is \emph{pointed at \(a\)} if it is
\[
 X^a+\sum_{0\ne d\in\N^n}q_dX^{a+Bd}.
\]
The vector \(d\) is its charge; \(a\) remains
a full exponent.  The cone \(B\N^n\) is
pointed because \(B\) is injective.

The localized upper global basis, with its
standard bar normalization, is the common
triangular basis of this ordinary quantum
cluster algebra
\cite[Theorem 9.5.1]{QinBases}.
Write \(b[a]\) for its element pointed at
\(a\in\mathsf M\).  At \(v=1\) it specializes to
the localized upper basis; the subset coming from
\(\mathcal A_{\sigma,v}\) specializes to the
ambient nonlocalized upper basis of \(\mathcal A_\sigma\).
Qin's standard elements \(I_a\) are
pointed at the same full exponents.
In the positive-charge completion,
\cite[(6.1), Definition 6.1.1 and Lemma 6.2.4]{QinBases}
gives
\begin{equation}
 b[a]=I_a+
   \sum_{0\ne j\in\N^n}c_{a,j}I_{a+Bj},
 \qquad c_{a,j}\in v^{-1}\Z[v^{-1}].
 \label{eq:negative-triangular-expansion}
\end{equation}
Only finitely many terms contribute to a
fixed charge box.

The estimate below adapts the distant-direction
argument of \cite[Sections 3.3--3.5]{HJ} to the
full word lattice.

\subsection{Laurent coefficients at a generic point}

We place the full-coefficient diagram in
\(\mathsf M_{\R}=\mathsf M\otimes_{\Z}\R\).
A wall of charge \(d\) is contained in
\[
 \{a\in\mathsf M_{\R}:d\cdot a_{\mathrm{mut}}=0\}.
\]
The initial walls are invariant under translations
in the frozen coordinate subspace.  The scattering
construction preserves these translations: intersections
of wall supports and the outgoing supports retain
the same translation directions.  Equivalently,
\eqref{eq:pairing-with-charge} identifies the frozen
subspace with the annihilator of all charges, which
is parallel to every wall in
\cite[proof of Proposition 3.18]{DM}.
We choose lifts of mutable reference points and paths
to \(\mathsf M_{\R}\).  Their wall crossings depend
only on the mutable projections, while the associated
monomials have exponents in \(\mathsf M\).

At a generic reference point, monomial expansions
are taken in the charge completion.  The next lemma
concerns each coefficient of such an expansion.

\begin{lemma}
\label{lem:generic-laurent-bar}
At every generic point of the quantum
cluster scattering diagram, each
coefficient of the transported \(b[a]\)
in based monomials is a bar-invariant
Laurent polynomial in a fixed root
of \(v\).
\end{lemma}

\begin{proof}
The theta functions have Laurent
polynomial coefficients at arbitrary
generic points, and those coefficients
are bar invariant for the cluster
initial data
\cite[Theorem 3.9, Proposition 3.12 and Lemma 4.3]{DM}.
The ordinary quantum cluster algebra
is contained in the middle algebra
\cite[Proposition 4.14]{DM}.
This middle algebra is the module spanned by
the relevant theta functions over a Laurent
polynomial coefficient ring.  After expressing
the parameter in \(v\) and taking the fixed root
extension, this ring is \(\Q[v^{\pm1/\kappa}]\).
The ordinary Laurent form is the one identified in 
\cite[Theorems 9.2.3 and 9.2.5]{QinBases}.
The Laurent form of each \(b[a]\)
therefore has a finite expression
\[
 b[a]=\sum_{\ell=1}^s p_\ell(v)\vartheta_\ell,
 \qquad p_\ell(v)\in\Q[v^{\pm1/\kappa}],
\]
with a finite index set.
The theta functions are linearly
independent and bar invariant.
Since \(b[a]\) is bar invariant,
\(\overline{p_\ell}=p_\ell\).
At every generic point, a fixed
based-monomial coefficient is
thus a finite sum of products of
bar-invariant Laurent polynomials.

The parameter conventions agree
with \eqref{eq:based-multiplication}.
In the compatibility convention
(47) of \cite{DM}, take
\[
 B_1(\varepsilon_i)=B\varepsilon_i,\qquad
 \Lambda_{\mathrm{DM}}=-L/2,\qquad
 t_{\mathrm{DM}}=v^{-2}.
\]
Then
\(\Lambda_{\mathrm{DM}}(a,B\varepsilon_i)=a_i\),
and their based multiplication is
exactly \(v^{L(u,w)}X^{u+w}\).
Thus the parameter \(v\) in this identification
is the one used in the triangular expansion
\eqref{eq:negative-triangular-expansion}.
\end{proof}

\subsection{The estimate}

For \(d,e\in\N^n\), write \(d\leq e\) for
coordinatewise inequality, and \(d<e\) for
\(d\leq e\) with \(d\ne e\).  Set
\[
 [0,e]=\{d\in\N^n:0\leq d_i\leq e_i
                         \text{ for every }i\}.
\]
The complement of this box is
an additive ideal of \(\N^n\).
Modulo that ideal, all charge
computations are finite.

\begin{lemma}
\label{lem:finite-box}
Assume \(n>0\).  Fix \(e\in\N^n\)
and an integral vector
\(\nu\in\mathscr K_R\) such that
\begin{equation}
 \nu_i\ne0\ (1\leq i\leq n),\qquad
 \nu\cdot d\ne0\ (0\ne d\in[0,e]).
 \label{eq:generic-direction}
\end{equation}
Choose a lift
\(\widetilde\nu\in\mathsf M\).
There is a generic point \(\theta\)
in the same Hall chamber, arbitrarily
close to \(\nu\), with the following
property.  For every finite set
\(\mathscr H\subset\mathsf M\), there
is \(N_0\) such that, for
\(N\geq N_0\) and \(h\in\mathscr H\),
transport of \(b[N\widetilde\nu+h]\)
to \(\theta\) has leading coefficient
one and zero coefficient at
\[
 N\widetilde\nu+h+Bd,\qquad 0\ne d\in[0,e].
\]
The same statement holds in the
classical chart after \(v=1\).
\end{lemma}

\begin{proof}
The case \(e=0\) is immediate.
Work first in the positive-charge
completion over \(\Q(v^{1/\kappa})\).
For charge series define
\begin{equation}
 \sigma_c(Y^d)=
       v^{-4 c_{\mathrm{mut}}\cdot d}Y^d.
 \label{eq:quantum-sigma}
\end{equation}
When \(c\in\Z^n\), its frozen part
is understood to be zero in this
formula.  Equation
\eqref{eq:pairing-with-charge}
implies, for every charge series
\(G\),
\begin{equation}
 GX^a=X^a\sigma_{-a}(G).
 \label{eq:move-mark-past-series}
\end{equation}

Traverse the line
\[
 s\longmapsto\nu+s(1,\ldots,1)
\]
from large positive to large
negative \(s\), using a lift to
\(\mathsf M_{\R}\).  A small generic
perturbation allows its reference
point at \(s=0\) to be a fully
generic \(\theta\) in the Hall
chamber, while preserving all
signs in \eqref{eq:generic-direction}.
Indeed, truncate the diagram above
total charge \(\sum_i e_i\).
Only finitely many relevant walls
and joints remain.  Avoiding joints
and preserving the finitely many
nonzero pairings is an open
condition, in which one can choose
a fully generic point.

Let \(\Ad_F\) denote quantum
transport from the positive
chamber to \(\theta\), and let
\(\Ad_{T'}\) denote transport
from \(\theta\) to the negative
chamber.  Choose constant-one
unit lifts in the rational
charge completion and put
\[
 H=T'F.
\]
Our convention is
\(\Ad_F(G)=FGF^{-1}\).
Such lifts are supplied by the
quantum wall factors.  Their
individual coefficients may
be rational in \(v\).

A wall normal is a positive
charge \(d\).  The wall can
meet the unperturbed line
only at
\[
 s=-\frac{\nu\cdot d}{\sum_i d_i}.
\]
It can be crossed before the
reference point only if
\(\nu\cdot d<0\), and afterward
only if \(\nu\cdot d>0\).
The perturbation preserves this
for boxed charges.  Products,
powers and inverse series
preserve these strict signs,
since pairings add.  Thus
\begin{align}
 [Y^d]F\ne0,\quad 0\ne d\leq e
     &\ \Longrightarrow\ \nu\cdot d<0,
      \label{eq:incoming-support}\\
 [Y^d]T'\ne0,\quad 0\ne d\leq e
     &\ \Longrightarrow\ \nu\cdot d>0.
      \label{eq:outgoing-support}
\end{align}
The series \(H\) and \(H^{-1}\)
need only have nonnegative
charges.

We calculate \(I_a\).
Put \(a^-=[-a_{\mathrm{mut}}]_+\),
taking positive parts coordinatewise.
The reachable injective
seed has negative-permutation
mutable leading degrees.
Its appropriate normalized
cluster monomial has full
leading exponent \(w\) with
\(w_{\mathrm{mut}}=-a^-\).
The frozen coordinates of this monomial
are included in \(w\).
At the reachable negative
chart it is the monomial
\(X^w\)
\cite[Corollary 4.13]{DM};
at the initial chart it is
\(H^{-1}X^wH\).

In \cite[(6.1)]{QinBases},
the standard product puts
the positive initial factor
on the left and the injective
factor on the right.  Its
initial factor has exponent \(a-w\)
with mutable part
\([a_{\mathrm{mut}}]_+\);
arbitrary frozen powers are
allowed after localization.
Dividing out the leading
Weyl scalar gives
\begin{align}
 I_a
  &=v^{-L(a-w,w)}X^{a-w}H^{-1}X^wH
       \notag\\
  &=X^a\sigma_{a^-}(H^{-1})H.
       \label{eq:standard-factorization}
\end{align}
Frozen directions pair
trivially with \(Bd\), explaining
their absence from \(\sigma\);
they remain in \(a\).
Conjugating by \(F\) and using
\(HF^{-1}=T'\) yields
\begin{equation}
 \Ad_F(I_a)=
 X^a\sigma_{-a}(F)\sigma_{a^-}(H^{-1})T'.
 \label{eq:transported-standard}
\end{equation}

Let \(a=N\widetilde\nu+h\), with
\(h\) fixed.  For large \(N\),
each coordinate of \(a_{\mathrm{mut}}\)
has the sign of the corresponding
coordinate of \(\nu\); hence
\[
 a^-=N[-\nu]_++\text{a fixed vector}.
\]
Fix \(0\ne d\leq e\).
A contribution to the coefficient
at \(a+Bd\) in
\eqref{eq:transported-standard}
comes from charges
\(d_1+d_2+d_3=d\) in
\(F,H^{-1},T'\).
The two \(\sigma\)-factors
contribute
\[
 4 a_{\mathrm{mut}}\cdot d_1
                 -4 a^-\cdot d_2
\]
to the parameter exponent.
Converting \(X^aY^d\) to the
based monomial \(X^{a+Bd}\)
contributes
\(-2 a_{\mathrm{mut}}\cdot d\).
The internal products of the
three charge monomials have
phases independent of \(N\).
The coefficient of \(N\) in
the total exponent is therefore
\begin{equation}
 2\bigl(
     \nu\cdot d_1-|\nu|\cdot d_2-\nu\cdot d_3
       \bigr).
 \label{eq:strict-negative-slope}
\end{equation}
Here \(2[-\nu]_++\nu=|\nu|\)
coordinatewise.

If \(d_1\ne0\), its contribution
is strictly negative by
\eqref{eq:incoming-support}.
If \(d_2\ne0\), its contribution
is strictly negative since
all \(\nu_i\ne0\).
If \(d_3\ne0\), use
\eqref{eq:outgoing-support}.
At least one charge is
nonzero, so every nonzero
contribution has strictly
negative slope in \(N\).

For a rational function, let
\(\deg_\infty\) be numerator
degree minus denominator degree,
with its rational-valued version
after root extension, and put
\(\deg_\infty0=-\infty\).
There are finitely many boxed
decompositions
\(d=d_1+d_2+d_3\).
Degrees of the rational
coefficients of \(F,H^{-1},T'\),
their internal phases and
the fixed offset contribute
a bounded amount independent
of \(N\).  For each of the finitely many
nonzero summands, its degree has the form
\(\beta_s-N\lambda_s\) with
\(\lambda_s>0\).  Take \(N\) larger than
all \(\beta_s/\lambda_s\) and the coordinate-sign
thresholds above.  Then
\begin{equation}
 \deg_\infty
     [X^{a+Bd}]\Ad_F(I_a)<0
       \quad(0\ne d\leq e)
 \label{eq:standard-negative-degree}
\end{equation}
for all sufficiently large
\(N\).  This bound is uniform
for finitely many offsets,
including their translates
\(h+Bj\) with \(j\leq e\).

Apply \(\Ad_F\) to
\eqref{eq:negative-triangular-expansion}.
Only \(j\leq d\) can
contribute at \(a+Bd\).
For \(j=0\), use
\eqref{eq:standard-negative-degree}.
For \(0<j<d\), use the same
estimate with offset \(h+Bj\)
and residual charge \(d-j\),
together with
\(\deg_\infty c_{a,j}\leq-1\).
For \(j=d\), the leading
coefficient of the transported
standard element is one,
and \(c_{a,d}\) itself has
degree at most \(-1\).
These bounds suffice even
though the triangular
coefficients can depend on
\(N\).  Degree of a finite
sum does not exceed the
maximum degree of its terms.
Every nonleading boxed
coefficient of \(\Ad_F(b[a])\)
thus has strictly negative
degree for large \(N\).

Lemma~\ref{lem:generic-laurent-bar}
says that this coefficient is
a bar-invariant Laurent
polynomial.  If nonzero,
its largest and smallest
exponents would be negatives
of one another.  Its largest
exponent could not be
strictly negative.
The coefficient therefore
vanishes exactly.
Constant-one transports
and nonnegative charges
preserve the leading
coefficient one.

Finally, specializing these Laurent coefficients
at \(v=1\) gives the classical scattering
expansion by \cite[Proposition 4.8]{DM}.
This proves the classical
assertion and the uniform
bound for the finite set
\(\mathscr H\).
\end{proof}

\begin{remark}
Vectors satisfying
\eqref{eq:generic-direction}
exist in \(\mathscr K_R\):
remove the finitely many
coordinate and charge
hyperplanes, choose a
rational point in the
remaining open set, and
multiply by a positive
integer.  The reference
point and the bound on
\(N\) are chosen for the prescribed box.
\end{remark}

\section{Elimination in a finite word category}
\label{sec:finite-elimination}

\begin{lemma}
\label{lem:pointed-comparison}
Suppose an element pointed at \(g\) has a
finite expansion in basis elements with
distinct full leading exponents, each supported
in its own translate of \(B\N^n\).
Every basis element occurring in this expansion
has its leading exponent in \(g+B\N^n\), and the
coefficient at \(g\) is one.

In particular, if two such basis elements
have leading exponents \(g\) and \(h\), then their
product at \(v=1\) has coefficient one
at the basis element with leading exponent \(g+h\).
\end{lemma}

\begin{proof}
Within a coset of \(B\Z^n\), put
\(u\preceq w\) if \(w-u\in B\N^n\).
This is a partial order since \(B\)
is injective.  If the finite expansion
had a nonzero term with leading exponent outside
\(g+B\N^n\), choose a minimal such
exponent.  An exponent inside the cone cannot
contribute to it.  Another outside
exponent could contribute only if it
were strictly smaller, contradicting
minimality.  Different cosets cannot
interact.  Its nonzero leading term
would survive in the pointed
element, a contradiction.
At \(g\), only the basis element
with that leading exponent can contribute,
and both leading coefficients
are one.

At \(v=1\), the product of two
pointed elements is pointed at
the sum of their leading exponents, with
coefficient one.  Apply the
first assertion to its finite
basis expansion.
\end{proof}

\begin{theorem}
\label{thm:finite-word}
Every rigid object \(M\) in every
finite word category satisfies
\(\rho_M=b_M\), where \(b_M\)
is the specialized upper global
basis element with the same
crystal label.
\end{theorem}

\begin{proof}
If \(n=0\), the stable initial
cluster-tilting object is zero.
Its cluster-tilting property
forces \(\underline{\cC_\sigma}=0\).
Every object of \(\cC_\sigma\) is thus
a sum of projective-injectives.
Its character is a frozen
cluster monomial by
\eqref{eq:actual-character},
and hence is the corresponding
upper basis element.
Assume from now on that \(n>0\).

By Lemma~\ref{lem:ambient-support},
\(\rho_M\) has a finite
expansion in the nonlocalized
ambient upper basis:
\begin{equation}
 \rho_M=\sum_c m_{M,c}b_c.
 \label{eq:finite-actual-row}
\end{equation}
After frozen localization,
these basis elements lie in
the common triangular basis
and have distinct full
leading exponents.
The character formula is
pointed at \(g_M\).
Lemma~\ref{lem:pointed-comparison}
therefore gives
\begin{equation}
 \rho_M=b[g_M]+
      \sum_{0\ne e\in\N^n}
          m_{M,e}\,b[g_M+Be],
 \label{eq:finite-row-cone}
\end{equation}
with finite support.

Suppose that \(m_{M,e}\ne0\)
for some \(e\ne0\).
Complete \(M\) to the
rigid object \(R\) of
Lemma~\ref{lem:hall-chamber}.
Its mutable indices form
a basis, so their positive
cone is full dimensional.
Avoiding the finitely many
hyperplanes in
\eqref{eq:generic-direction}
for the box \([0,e]\),
choose rational positive
coefficients and multiply
by a common positive
integer.  We obtain a
direct sum
\[
 P=\bigoplus_i R_i^{p_i}
       \ \oplus\ \text{projective-injective summands},
 \qquad p_i\in\Z_{>0},
\]
such that \(\nu=(g_P)_{\mathrm{mut}}\)
satisfies those conditions.
Add positive multiplicities
of all projective-injective
summands needed by \(M\);
this changes only the
frozen coordinates of
\(g_P\).

For all sufficiently large
integers \(N\), there is
a complement \(Y\)
with
\begin{equation}
 P^{\oplus N}\cong M\oplus Y.
 \label{eq:actual-probe-complement}
\end{equation}
All three objects are
rigid and belong to
\(\add R\), and
\(g_Y=Ng_P-g_M\).
Choose a generic
\(\theta\) as in
Lemma~\ref{lem:finite-box}
for this single box.
Writing \(\Phi_\theta\)
for classical transport
from the positive chart,
Lemma~\ref{lem:hall-chamber}
gives
\begin{equation}
 \Phi_\theta(\rho_{P^{\oplus N}})
      =x^{Ng_P}.
 \label{eq:probe-character-monomial}
\end{equation}
For large \(N\), the
finite-box lemma gives
exactly the same boxed
coefficients for
\(b[Ng_P]\).

We claim that the upper
basis row of
\(P^{\oplus N}\) has
zero coefficient at
every nonzero offset
\(d\leq e\).
Its finite expansion has
the cone form
\eqref{eq:finite-row-cone}.
Transport keeps the leading
coefficient of every
basis element equal to
one, and its corrections
have nonnegative charge.
Compare the coefficient
at \(Ng_P+Bd\), using
an order extending the
coordinatewise partial
order on \([0,e]\).
The leading element
\(b[Ng_P]\) contributes
zero there by the
finite-box lemma.
Any other element that
contributes has offset
at most \(d\).
Those at strictly
smaller nonzero offsets
have already been
eliminated.  The sole
remaining contribution
is the row coefficient
at offset \(d\), with
leading multiplier one.
Equation
\eqref{eq:probe-character-monomial}
forces it to vanish.
Offsets outside or
incomparable with the
box cannot enter this
comparison.  Induction
gives
\begin{equation}
 m_{P^{\oplus N},d}=0
       \qquad(0\ne d\leq e).
 \label{eq:probe-row-vanishing}
\end{equation}

For the absolute rows defined in
Section~\ref{sec:geometry},
Proposition~\ref{prop:absolute-product}
and the direct-sum decomposition
\eqref{eq:actual-probe-complement}
give
\begin{equation}
 a_{P^{\oplus N}}=a_Ma_Y.
 \label{eq:absolute-probe-product}
\end{equation}
All row coefficients
in this identity are
nonnegative.  The
specialized upper-basis
structure constants are
nonnegative too: they
are sums of the
restriction multiplicities
in Lusztig's construction.

The offending element
\(b[g_M+Be]\) has a
positive coefficient
in \(a_M\).
The leading element
\(b[g_Y]\) has
coefficient one in
\(a_Y\), by
Lemma~\ref{lem:pointed-comparison}.
Both factors belong to the nonlocalized ambient upper
basis, since they occur in the finite rows of \(M\) and
\(Y\).  Their product lies in \(\mathcal A_\sigma\)
and has a finite ambient upper-basis expansion.
After localization, Lemma~\ref{lem:pointed-comparison}
applied to this finite expansion gives coefficient one
at the leading upper element, whose full exponent is
\[
 g_M+Be+g_Y=Ng_P+Be.
\]
Consequently \(b[Ng_P+Be]\) is itself an ambient
nonlocalized upper element.  The nonnegative ambient
structure constants apply, so the right
side of
\eqref{eq:absolute-probe-product}
has a strictly positive
coefficient at that
exponent.  On the left,
that coefficient is
\(\lvert m_{P^{\oplus N},e}\rvert=0\)
by
\eqref{eq:probe-row-vanishing},
a contradiction.

It follows that
\(\rho_M=b[g_M]\).
The same-label unit
diagonal in
Lemma~\ref{lem:unit-diagonal}
identifies this single
surviving element with
the upper global
basis element carrying
the crystal label of
the component containing
\(M\).
\end{proof}

\section{The global theorem and its consequences}\label{sec:consequences}

\subsection{Proof of the open orbit conjecture}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
Choose $X$ in the open orbit of $Z$. It is rigid by Lemma~\ref{lem:rigid-open}. Proposition~\ref{prop:rigid-quotient} gives a rigid quotient $Y\in\cC_\sigma$ and a bijection between the signed upper basis coefficients of $\varphi_X$ and $\varphi_Y$. Theorem~\ref{thm:finite-word} makes $\varphi_Y$ a single upper basis element with coefficient $1$. The coefficient bijection gives the same statement for $\varphi_X=\rho_Z$. Lemma~\ref{lem:unit-diagonal} identifies that element as $b_Z$. For a disconnected graph, the module varieties are products and both bases are tensor products, so the result holds componentwise.
\end{proof}

\subsection{Characteristic cycle rows in type \texorpdfstring{$A$}{A}}
Let $Q$ be an equioriented type $A$ quiver and put $E=E_{\mathbf d}$.
Its $G_{\mathbf d}$-orbits are finite in number. The conormal
closures $Z_S=\overline{T^*_S E}$ are the components of
$\Lambda_{\mathbf d}$. The stabilizer of a representation is
the group of units of its endomorphism algebra, a nonempty
open subset of a complex vector space. It is connected, so
the irreducible equivariant local system on each orbit is
the constant rank-one system. The Lusztig simple perverse
sheaves are therefore $\IC_D$, and their labels are $Z_D$
\cite{Lusztig91}.

For fixed $S,D$, write
\[
       n_{S,D}=[Z_S]\CC(\IC_D).
\]
Perverse normalization makes these multiplicities nonnegative
\cite[Proposition~2.5(7)]{DengXu}. The principal component has
multiplicity $n_{S,S}=1$, the rank of the constant local system.

\begin{proposition}\label{prop:microlocal-row}
If $Z_S$ has an open $G_{\mathbf d}$-orbit and
\[
                     \rho_{Z_S}=\sum_D m_{S,D}b_{Z_D},
\]
then $|m_{S,D}|=n_{S,D}$ for every $D$.
\end{proposition}
\begin{proof}
Let $\widehat S$ be the dual orbit in $E^*$, characterized by
$Z_S=\overline{T^*_{\widehat S}E^*}$ under
$T^*E=E\times E^*=T^*E^*$. The regular conormal locus is
\[
 (T^*_S E)_{\mathrm{reg}}
   =T^*_S E\setminus\bigcup_{S'\ne S}Z_{S'}.
\]
It is nonempty, invariant and open in $Z_S$, and is contained
in $S\times\widehat S$ \cite[\S4, equation~(4)]{DengXu}.
Its intersection with the open orbit is nonempty and invariant,
so that entire orbit lies in this locus. Choose $X=(x,y)$ on it.

Since $y\in\widehat S$, the conormal fiber has dimension
$s_X=\dim L_y=\dim E-\dim\widehat S$.
The local formula of \cite[Proposition~4.6]{DengXu} gives
\begin{equation}\label{eq:microlocal-euler}
 \chi\bigl((\phi_{f_y}\IC_D)_x\bigr)
   =(-1)^{\dim E-\dim\widehat S}n_{S,D}.
\end{equation}
By Lemma~\ref{lem:absolute-row}, the left side is
$(-1)^{s_X}|m_{S,D}|$. The exponents agree, hence
$|m_{S,D}|=n_{S,D}$.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:conormal} in type $A$]
Theorem~\ref{thm:main} gives $m_{S,D}=\delta_{S,D}$.
Proposition~\ref{prop:microlocal-row} gives the characteristic
cycle multiplicities. For a finite product of type $A$ spaces,
orbits and conormal bundles are products, intersection cohomology
complexes are external products, and characteristic cycle
multiplicities multiply \cite[Proposition~2.5(1)]{DengXu}.
Orbit dimensions add, so an orbit
open in the product conormal projects to an open orbit in
every factor. Applying the result to each factor proves the
product assertion.
\end{proof}

\subsection{The \texorpdfstring{$\mathrm{GL}_N$}{GL(N)} Vogan variety}
Let $F$ be a nonarchimedean local field of characteristic zero,
let $W_F$ be its Weil group, and write
$|\cdot|:W_F\to\R_{>0}$ for the absolute value character.
For a semisimple infinitesimal parameter
$\eta:W_F\to\mathrm{GL}(U)$ with $\dim U=N$, the Vogan variety
and its group are
\[
 V_\eta=\{z\in\End_\C(U):\eta(w)z\eta(w)^{-1}=|w|z\text{ for all }w\},
 \qquad H_\eta=Z_{\mathrm{GL}(U)}(\eta).
\]
Decompose the semisimple representation as
\[
                  U=\bigoplus_\tau \tau\otimes U_\tau,
\]
where the $\tau$ are pairwise nonisomorphic irreducible Weil representations. Schur's lemma gives
\begin{equation}\label{eq:vogan-lines}
 H_\eta\simeq\prod_\tau\mathrm{GL}(U_\tau),
 \qquad
 V_\eta\simeq\bigoplus_\tau\Hom(U_\tau,U_{\tau|\cdot|}).
\end{equation}
Only the finitely many nonzero multiplicity spaces occur.

If $\tau\simeq\tau|\cdot|^k$, determinants give
$|\cdot|^{k\dim\tau}=1$. The absolute value of a Frobenius
element differs from $1$, so $k=0$. Every finite support in
\eqref{eq:vogan-lines} is therefore a disjoint union of finite
equioriented type $A$ lines, with zero multiplicity gaps
separating components. On each twist line the cotangent trace
pairing is the usual multiplicity-space pairing times the
nonzero constant $\dim\tau$. Rescaling the reverse coordinates
identifies the conormal geometry with the type $A$ geometry.

\begin{proof}[Completion of the proof of Theorem~\ref{thm:conormal}]
The isomorphism \eqref{eq:vogan-lines} respects the group action
and conormal varieties, so the product result proves the
characteristic cycle assertion. The geometric local Langlands
correspondence labels the irreducible representations with
infinitesimal parameter $\eta$ by the complexes $\IC_D$;
write $\pi_D$ for the representation with this label.
Let $\phi_S$ be the Langlands parameter corresponding to $S$.
The ABV occurrence criterion is
\[
 \Pi^{\mathrm{ABV}}_{\phi_S}
   =\{\pi_D:[Z_S]\CC(\IC_D)\ne0\};
\]
see \cite[\S2.4]{Riddlesden} and
\cite[proof of Proposition~3.2.1]{CFK}.
The characteristic cycle formula makes this set
$\{\pi_S\}$, proving \cite[Conjecture~2.4.7]{Riddlesden}.
\end{proof}

\subsection{Rigid products and real simple modules}
For a rigid module $X$, let $c_X$ be the crystal label of the
component $\overline{G_{\dim X}X}$. Let
$G_q^\up(c)$ denote the integral upper global basis in the
standard quantum-group parameter $q$. We use a quiver Hecke
algebra over a field $k$ of characteristic zero with symmetric
defining polynomials: $Q_{ii}=0$, and for $i\ne j$,
$Q_{ij}(u,w)$ is a nonzero homogeneous polynomial of degree
$-c_{ij}$ in $u-w$, satisfying $Q_{ij}(u,w)=Q_{ji}(w,u)$.
Let $L_c$ be the finite-dimensional graded self-dual simple with label $c$, and
write $L\langle a\rangle$ for grading shift by $a$, so that
$[L\langle a\rangle]=q^a[L]=v^{2a}[L]$ in the graded Grothendieck group.
The upper basis corresponds to these simple classes and
multiplication to convolution, denoted $\circ$
\cite[Theorems~2.1.2, 2.1.4]{KKKO}.

\begin{corollary}\label{cor:real}
If $X,Y$ and $X\oplus Y$ are nilpotent rigid preprojective modules, then for some integer $a$,
\[
       G_q^\up(c_X)G_q^\up(c_Y)=q^aG_q^\up(c_{X\oplus Y}),
       \qquad
       L_{c_X}\circ L_{c_Y}\simeq L_{c_{X\oplus Y}}\langle a\rangle,
\]
In particular $L_{c_X}$ is real for every rigid $X$: its convolution square is simple.
\end{corollary}
\begin{proof}
By Theorem~\ref{thm:main} and \eqref{eq:ordinary-product},
\[
       b_{c_X}b_{c_Y}=\rho_X\rho_Y=\rho_{X\oplus Y}=b_{c_{X\oplus Y}}.
\]
Write the quantum multiplication as
\[
 G_q^\up(c_X)G_q^\up(c_Y)=\sum_c p_c(q)G_q^\up(c),
 \qquad p_c(q)\in\N[q,q^{-1}].
\]
The coefficients are graded composition multiplicities in the quiver Hecke category. At $q=1$ the displayed classical identity says $p_c(1)=0$ unless $c=c_{X\oplus Y}$, and that the remaining value is $1$. Nonnegativity forces every other polynomial to vanish and the remaining polynomial to be $q^a$ for an integer $a$. Hence the convolution has a single composition factor counted with total multiplicity one, which means it is simple with the indicated integer grading shift. Taking $Y=X$ proves reality, since $X\oplus X$ is rigid whenever $X$ is.
\end{proof}

For type $A$ affine Hecke algebras over $\C$, let the parameter
$t\in\C^*$ have infinite multiplicative order. The integral-spectrum
category consists of finite-dimensional modules whose commuting
Bernstein generators have eigenvalues in $t^\Z$.
Theorems~12--13 of \cite{LNT} identify simple multisegment classes
with the specialized upper basis and parabolic induction with
multiplication. Hence a multisegment whose preprojective
component has an open orbit gives a simple affine Hecke module
whose induction square is simple.

\end{document}